\documentclass[11pt,letterpaper]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black,
  pdftitle={Reciprocal, multiplicative, and abelian obstructions to rational Diophantine septuples},
  pdfauthor={Jing Qian}
}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\iu}{\mathrm{i}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\End}{End}

\setlist[itemize]{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\title{\LARGE Reciprocal, multiplicative, and abelian obstructions\\
to rational Diophantine septuples}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 11D09; Secondary 11G05, 11G30, 14G05, 14J27, 14K02. Code and exact symbolic verification scripts: \url{https://github.com/Civitasmass/diophantine-septuple-geometry} (tag \texttt{v1.0}).}\\
\normalsize Independent Researcher}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove structural, arithmetic, and geometric obstructions to three algebraic families of candidate rational Diophantine septuples with distinct nonzero entries and nonzero square edge values. First, for geometrically integral quadratic-cover families with three conjugate pairs and a rational anchor, we establish a conditional branch-degree bound, close all constant-norm covers of covering genus at most one via a uniform two-adic multiplication congruence and Artin--Schreier obstruction, and exclude moving-Pythagorean translated conics by elliptic two-descent. Second, for three constant-product reciprocal pairs with a seventh entry, we decouple the pairwise square conditions into an elliptic-curve lattice, prove everywhere local solubility, classify switched Picard-number-twenty elliptic K3 surfaces, establish an exact moving canonical-height cancellation inequality forcing geometric rank at least two on low-genus bases under explicit ramification hypotheses, and rule out rational solutions of all heights on four saturated rank-one Pythagorean fibers. Third, for elliptic arithmetic progressions on Jacobi and Edwards quartics, we determine the sharp minimum generic square-class rank of eleven, prove an arithmetic diagonal squareness theorem, obtain odd-place lower bounds, prove descent of separated abelian coordinates to elliptic quotients, and establish a line-free genus-two Kummer quartic obstruction. The existence of a rational Diophantine septuple remains open.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

A \emph{rational Diophantine $n$-tuple} is a set $\{a_1,\dots,a_n\}\subset\QQ^\times$ of $n$ distinct nonzero rational numbers such that $1+a_ia_j\in(\QQ^\times)^2$ for all $1\le i<j\le n$ (and over a characteristic-zero function field $F$, distinct nonzero elements of $F^\times$ with $1+a_ia_j\in(F^\times)^2$). Over the positive integers, finiteness of Diophantine quintuples was proved by Dujella \cite{Dujella2004} and nonexistence by He, Togb\'e, and Ziegler \cite{HTZ2019}. Over $\QQ$, Gibbs gave rational sextuple examples \cite{Gibbs2006}. Infinitely many rational Diophantine sextuples exist \cite{DKMS2017}; for the square-denominator case see \cite{DKP2019}, and for related work on quintuples and general background see \cite{Stoll2019,Dujella2024}. The existence of a rational Diophantine septuple remains open.

Whereas the companion paper \cite{Qian2026a} studies the non-regular spectral Grassmannian threefold $Z_{3,7}\subset\mathrm{Gr}(3,7)$ inside seven-by-seven witness frames, the present paper analyzes three complementary algebraic mechanisms that naturally attempt to compress the $21$ pairwise conditions $1+a_ia_j=\square$ of a septuple without relying on classical regular-quadruple identities:
\begin{enumerate}
\item \emph{Quadratic-cover families} (Sections~\ref{sec:quad-const}--\ref{sec:quad-moving}), consisting of three Galois-conjugate pairs $\{x_i,\sigma x_i\}$ ($i=1,2,3$) over a quadratic extension $K/F$ together with an $F$-rational anchor~$a$.
\item \emph{Constant-product reciprocal-pair $6+1$ lattices} (Sections~\ref{sec:lattice-k3}--\ref{sec:heights-fibers}), consisting of three pairs $\{x_i,c/x_i\}$ ($i=1,2,3$) of common product~$c$ together with a seventh entry~$w$.
\item \emph{Elliptic and abelian group-law configurations} (Sections~\ref{sec:jacobi-edwards}--\ref{sec:abelian-kummer}), arising from arithmetic progressions and translates on Jacobi quartics, Edwards curves, general abelian varieties, and genus-$2$ Kummer quartics.
\end{enumerate}
Related work includes two-anchor section obstructions \cite{rStation26}, reciprocal elliptic spokes \cite{rStation116,rStation117}, Piezas abelian surfaces \cite{rStation159}, and antipodal templates \cite{rStation192}. The last reference permits zero squares; throughout this paper, all entries are required to be distinct and nonzero, and all $1+a_ia_j$ must be nonzero squares.

\subsection{Statement of main theorems}\label{subsec:theorems}

All curves below are smooth projective normalizations, geometric counts are over an algebraic closure of characteristic zero, and arithmetic statements are over $\QQ$ unless specified otherwise.

\begin{theorem}[Quadratic covers: branch degree, $2$-adic closure, and moving descent]\label{thm:quad}
Let $C$ be a smooth projective geometrically integral curve over $\QQ$ with function field $F=\QQ(C)$, let $K=F(\sqrt{D})$ be a quadratic extension with involution $\sigma$, and assume that the smooth projective curve $C_K$ with function field $K$ is geometrically integral over $\QQ$. Suppose $\{a,\allowbreak x_1,\allowbreak \sigma x_1,\allowbreak x_2,\allowbreak \sigma x_2,\allowbreak x_3,\allowbreak \sigma x_3\}\subset K^\times$ is a Diophantine septuple with $a\in F^\times$ and $x_i\ne\sigma x_i$. Write $n_i=x_i\sigma x_i\in F^\times$ for the three pair norms.
\begin{enumerate}
\item[(a)] \emph{(Conditional branch degree and local sharpness.)} Suppose $a$ and $n_1,n_2,n_3$ are constant in $\QQ^\times$ and the nine classes $n_1,n_2,n_3$ and $1-N_r$ ($N_r\in\{n_1n_2,\allowbreak n_1n_3,\allowbreak n_2n_3,\allowbreak a^2n_1,\allowbreak a^2n_2,\allowbreak a^2n_3\}$) are $\FF_2$-linearly independent in $\QQ^\times/(\QQ^\times)^2$. Then every closed branch point of the quadratic cover $K/F$ has residue degree divisible by $512$. Writing $B$ for the branch divisor, we obtain $2g(C_K)+2-4g(C)=\deg B\in 512\ZZ$. If the cover ramifies, then $g(C_K)\ge 2g(C)+255$; in particular, for $g(C)=0$ ramification is automatic, $512\mid (2g(C_K)+2)$, and $g(C_K)\ge 255$. The local factor $512$ is sharp over completions at a single separable branch (realized for $a=8$, $(n_1,n_2,n_3)=(3,8,15)$, where the six curves $Y^2=t(t+1)(t+N_r)$ all have algebraic rank~$1$ and pairwise distinct vectors of Frobenius traces at $\{29,37,41,43\}$, and generic independence persists in the one-parameter family $a=8+u$ over $\QQ(u)$).
\item[(b)] \emph{(Complete constant-norm obstruction in genus $\le 1$.)} Assume $n_1,n_2,n_3\in\QQ^\times$ are constant and $g(C_K)\le 1$ (so $g(C)\le 1$). Then no such Diophantine septuple exists, even if the anchor $a\in F^\times$ varies freely. Specifically:
  \begin{itemize}
  \item Every constant-norm pattern other than $(h,h,1/h)$ (with $h,1+h\in(\QQ^\times)^2$, $h\ne 1$) is excluded directly by divisor-support separation on $E_N:Y^2=t(t+1)(t+N)$ and a $3$-adic congruence modulo~$9$; for $(h,h,1/h)$, any nonconstant anchor satisfies $\deg_C(a)\ge 10$ (equivalently $\deg_z(a)\ge 10$ when $F=\QQ(z)$), and two conjugate pairs with $n_in_j\ne 1$ on a cover of genus $\le 1$ forbid any constant anchor.
  \item In the remaining reciprocal pattern $(h,h,1/h)$, the uniform $2$-adic multiplication congruence $t\circ[N]\equiv t^N\pmod{4}$ in a restricted Laurent algebra over a local completion of $\QQ(P)$, combined with the Vi\`ete relation $XY+XZ+YZ=0$ and an Artin--Schreier obstruction modulo~$8$, rules out every $h\in(\QQ^\times)^2\setminus\{1\}$ with $1+h\in(\QQ^\times)^2$.
  \end{itemize}
\item[(c)] \emph{(Moving-Pythagorean $2$-descent.)} Set $h(z)=((z^2-1)/(2z))^2$ on $F=\QQ(z)$ and consider a moving reciprocal pattern $(h,h,1/h)$ over $K=F(\sqrt{D(z)})$ with $g(C_K)\le 1$. Then $D(z)$ may be taken squarefree of degree $2$ or $4$, coprime to $z(z^2-1)(z^2+1)$, and the quadratic-twist elliptic curve $E_D:Y^2=X(X+D(z^2-1)^4)(X+D(2z)^4)$ over $F$ must have positive Mordell--Weil rank. For every translated/scaled conic $D(z)=\lambda(2-(z-b)^2)$ ($\lambda\in\QQ^\times$, $b\in\QQ$), either $\lambda$ fails the norm condition from $\QQ(\sqrt{2})$ or $\rank E_D(F)=0$, excluding all such families. More generally, an explicit scale-invariant three-test $2$-descent criterion excludes every squarefree $D(z)$ of degree $2$ or $4$ coprime to $z(z^2-1)(z^2+1)(z^4-6z^2+1)$ passing the tests (certified, e.g., for $D(z)=(2-(z-5)^2)(2-(z-19/3)^2)$, even though its splitting quartic $v^2=D(z)$ has algebraic rank~$1$ with point $z=49/6$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Constant-product $6+1$ lattice, local solubility, and switched Picard-$20$ K3 surfaces]\label{thm:lattice-k3}
Fix $c\in\QQ^\times\setminus\{\pm 1\}$ with $1+c=r^2\in(\QQ^\times)^2$, and consider six distinct nonzero entries $\{x_1,c/x_1,x_2,c/x_2,x_3,c/x_3\}$ (requiring $x_i^2\ne c$, $x_i\ne x_j$, and $x_ix_j\ne c$ for $i\ne j$) together with a seventh entry $w\in\QQ^\times$. Let $E_c:Y^2=X(X+1)(X+c^2)$ with $T=(c,c(c+1))\in E_c(\QQ)$ and $D=2T=(0,0)$. Over the ground field $F$, put $A_c=\ker\delta_{-1}\le E_c(F)$ using the root and infinity conventions of Lemma~\ref{lem:split-descent}; a \emph{usable argument} $t\in F^\times$ satisfies $1+ct,1+c/t\in(F^\times)^2$ (equivalently, $ct$ is the abscissa of a point of $A_c\setminus E_c[2]$), and a \emph{triangle} consists of three usable arguments different from~$1$ whose product is~$1$ (repetitions allowed).
\begin{enumerate}
\item[(a)] \emph{(Algebraic decoupling and open lift equivalence.)} For two pairs $\{x,c/x\}$ and $\{y,c/y\}$ with $x^2,y^2\ne c$, $x\ne y$, and $xy\ne c$, the pairwise square conditions between them hold if and only if $t=xy/c$ and $u=x/y$ are usable arguments; lifting $(t,u)$ to $(x,y)$ requires $ctu\in(F^\times)^2$ together with the open distinctness filters $t,u,tu\ne 1$ and $t\ne u$. For three pairs, the six normalized arguments, up to inversion, are the pairwise ratios of four labels $(1,b_1,b_2,b_3)$ with $cb_1b_2b_3\in(F^\times)^2$. Regularity $R_4(x,c/x,y,c/y)=0$ holds if and only if $u=t(P+T)$ or $t(P-T)$ for $t(P)=t$ (equivalently, the two points on $E_c$ differ by $\pm T$ after choices of signs), and on the non-regular locus $R_4,R_5$ vanish identically on no subset in either parameter space of Section~\ref{subsec:decoupling} (certified by $35/35$ and $21/21$ nonvanishing evaluations, including the explicit non-regular quadruple at $c=21/4$ with $R_4=26350224879741/108175210000$). When $c=m^2$ ($m\in\QQ^\times\setminus\{\pm 1\}$, $1+m^2=r^2$), setting $x_i=ms_i^2$ with $w=m$ reduces all $21$ edges to the nine abscissas $X=m^2s^2$ for $s\in\{s_i,s_is_j,s_i/s_j\}$ lying in $2E_{m^2}(\QQ)$, subject to the distinctness filters.
\item[(b)] \emph{(Everywhere local solubility.)} For every $c=m^2$ with $1+m^2\in(\QQ^\times)^2$ (and more generally every $c$ with $1+c\in(\QQ^\times)^2$ and arbitrary seventh $w$), the $6+1$ reciprocal-pair system has solutions over $\RR$ and over every $\QQ_p$ (obtained for $c=m^2$ in a relative neighborhood of $s_1=s_2=s_3=1$ avoiding the proper equality loci, and for general $c$ at large $x_j=wL^2(1+j/L)$).
\item[(c)] \emph{(Necessary projection covers and switched Picard-$20$ elliptic K3 surfaces.)} On the seven one-variable necessary covers of the $6+1$ system specified in Table~\ref{tab:projections} (with $\rho=q/p$, $d'=s_1/s_2$, and $w$ reserved for the seventh entry), smooth geometric components have genera $(33,25,13)$ for $c$ with fixed $A,B$; $(1793,321)$ for $m$ with fixed $s_1,s_2$; $(1,0)$ for $c$ with fixed $\rho$; $(9,5)$ for $p$ with fixed $c,\rho$; $5$ for $m$ with fixed $d'$; $(193,81)$ for $s_2$ with fixed $m,d'$; and $49$ for a moving seventh entry~$w$ over six fixed entries. Treating $t=b_1$ as parameter yields the switched elliptic K3 surface $J_t:y^2=(z+1)(z+t)(z+1/t)$ (singular fibers $2I_2^*+I_0^*+I_2$, Picard number $\rho=20$, rational and geometric rank~$1$, torsion $(2,2)$) and its base change $J_{s^2}$ ($2I_4+2I_0^*+2I_2$, $\rho=20$, geometric rank~$2$, rational rank~$1$, $2J_{s^2}(\QQ(s))=\ZZ P$ for $P=(0,1)$). Consequently, in the square model $c=m^2$, a usable argument $s^2$ cannot have $s$ as a free rational parameter (all multiples satisfy $z(nP)|_{s=1}=1/n^2-1<0$ for $|n|>1$), and in an oriented nontrivial multiplicative triangle over $\QQ(t)$, at most one ratio has degree~$1$ (all ten Mazur torsion numerators for $P$ have no nonzero rational root, and odd multiples at $t=0$ have leading coefficient $n^2-1$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Moving height cancellation, rank-$\ge 2$ obstruction, and all-height fiber exclusions]\label{thm:heights-fibers}
Keep the notation of Theorem~\ref{thm:lattice-k3} for a three-pair constant-product Diophantine sextuple $\{x_i,c/x_i\}_{i=1}^3$ (with or without a seventh entry~$w$).
\begin{enumerate}
\item[(a)] \emph{(Exact moving canonical height and cancellation inequality.)} Let $C/\QQ$ be a smooth projective geometrically integral curve of genus~$g$ with nonconstant $c\in\QQ(C)$ of degree $d=\deg c\ge 1$ and $1+c=r^2$, and assume the six entries form a Diophantine sextuple over $\QQ(C)$. The canonical height $\lambda(P)=\lim_{k\to\infty}4^{-k}h(t(2^kP))$ on $E_c(\CC(C))$ is given by the exact local formula~\eqref{eq:exact-height} in Section~\ref{subsec:moving-height}. For every nondegenerate multiplicative triangle $t(P)t(Q)t(R)=1$ ($P,Q,R\in A_c$), one has
\begin{equation}\label{eq:cancel-intro}
  2|\langle P,Q\rangle| \;\le\; \lambda(R) + d + \tfrac{1}{2}e,
\end{equation}
where $e$ is the sum of full ramification indices at places where $c-1$ has order $k\ge 2$. For constant $c\in\QQ^\times\setminus\{\pm 1\}$, the right-hand error vanishes and $j(E_c)$ is nonintegral ($\End_{\Qbar}(E_c)=\ZZ$), excluding every nonconstant genus-$\le 1$ family even over $\Qbar$.
\item[(b)] \emph{(Geometric rank $\ge 2$ on low-genus moving bases.)} Suppose $g(C)\le 1$ and $c\in\QQ(C)$ is nonconstant with $1+c=r^2$. If $e=0$, every nontorsion point $P\in A_c\setminus\langle T\rangle$ satisfies $\lambda(P)>d/4$; more generally, if $5J+6e<3d$ (where $J$ is the ramification penalty over $0,\infty,-1$ in Section~\ref{subsec:rank-two}), every such point satisfies $\lambda(P)>(d+e/2)/5$. The geometric rank satisfies $\rank E_c(\CC(C))\le R_{\mathrm{out}}$ (the outside ramification over $\{0,\infty,1,-1\}$), and every low-index multiplicative triangle $(1,1,1)$ or $(2,1,1)$ maps onto one of five necessary covers with genus bounds $2,2,\ge 2,2,\ge 3$, respectively. Therefore, under $e=0$ or $5J+6e<3d$, the three points of each triangle span rank at least~$2$ in $E_c(\QQ(C))$ (forcing $R_{\mathrm{out}}\ge 2$). Separately, attempting to collapse two pairs via the joint addition law on $Y^2=1+(m^2+m^{-2})x^2+x^4$ fails on both outputs (rank-$0$ curve $Y^2=X^3+4X$) and, for any fixed rational $x\ne 0,\pm 1$, yields necessary covers of genus $13$ (and $33$ with $1+m^2=r^2$) even on one coincidence.
\item[(c)] \emph{(Finiteness on rank-$\le 1$ fibers and all-height exclusions.)} Over $\QQ$, for any $c=a/b$ with explicit height constants $U=4(|a|+b)^2$, $V_+=16(a^2-b^2)^2$, $V=16(|a|+b)^2\max(|a|b,(|a|-b)^2)$, and $W=32(|a|+b)^2$, the arithmetic canonical height satisfies $3h(t)-\log V\le 3\lambda(P)\le 3h(t)+\log U$ and the triangle cancellation bound $2|\langle P,Q\rangle|\le\lambda(R)+\frac{1}{3}\log(U^2V^2W^3)$ holds on nonreciprocal triangles. Consequently, every fiber $c$ with $\rank E_c(\QQ)\le 1$ admits only finitely many constant-product sextuples (and hence finitely many $6+1$ septuples). Moreover, on the three rank-$2$ fibers $c\in\{91/9,133/36,240/49\}$ (all with torsion $(4,2)$, verified algebraically), every multiplicative triangle has nonvanishing signed group sum; and on the four saturated rank-$1$ Pythagorean fibers
\[
  c \in \Big\{\frac{64}{225},\;\frac{225}{64},\;\frac{400}{441},\;\frac{1600}{81}\Big\}
\]
(all with torsion $(8,2)$ and verified generator index~$1$), the integer inequality $H^{3Cs^2}>V^{Cs^2}B^{256}$ (with $H=H(t(16G))$ and independent $32G$ confirmation) together with nonzero $p$-adic valuation determinants ($16,16,-128,64$) proves that \emph{no} constant-product rational sextuple (and hence no $6+1$ septuple) exists at any height.
\end{enumerate}
\end{theorem}

\begin{theorem}[Jacobi square-class lattice, sharp $11$-test optimality, AP Diagonal Theorem, and finiteness]\label{thm:jacobi}
Let $J:y^2=1+Lx^2-kx^4$ ($k=c^2\in(\QQ^\times)^2$, $L\in\QQ$, origin $O=(0,1)$) be a smooth Jacobi quartic with normalized coordinate $a(P)=cx(P)^2$ and $2$-isogenous Weierstrass quotient $\pi:J\to E:Y^2=X(X^2+LX-k)$ ($\xi=1/x^2$, $T=(0,0)$). For the generic calculation, take $G_1,\dots,G_r$ to be the projections on $J^r$ and put $P_i=v_i\cdot\mathbf{G}$ for nonzero vectors $v_1,\dots,v_7\in\ZZ^r$ distinct up to sign; arithmetic assertions below concern rational points satisfying the stated open conditions, with the $21$ pairwise conditions $F(P_i,P_j)=1+a(P_i)a(P_j)\in(\QQ^\times)^2$.
\begin{enumerate}
\item[(a)] \emph{(Exact square-class lattice and sharp minimum $11$.)} Via a normalized divisor identity accounting for Picard $2$-torsion on $E^r$ (proved via axis restrictions and double-cover monodromy), the $\FF_2$-rank of the $21$ function-field square classes $F(P_i,P_j)$ equals $V-C$, where $V$ and $C$ are the vertex and connected-component counts of the edge graph on nonzero classes $\{v_i\pm v_j\}/\{\pm 1\}$. Across all $7$-tuples in a free abelian group, the sharp minimum rank is~$11$, attained precisely, up to reordering and individual point negations, by the consecutive arithmetic progression (AP) $(v,2v,\dots,7v)$ or the odd progression $(v,3v,\dots,13v)$ for any nonzero lattice vector $v\in\ZZ^r$ (whereas general translated APs $(P+iQ)_{i=0}^6$ have rank~$15$, $2\times 3+1$ grids have rank~$16$, and seven independent generators have rank~$21$). Allowing rational torsion shifts cannot lower the rank below the free lower bound when projections are distinct nonzero up to sign. On the classical model $L=k-1$ with $c^2\ne 1$, alternating the entry signs gives AP rank~$19$ (and $17$ on $y^2=(1-x^2)(1-c^2x^2)$ with $c^2\ne 1$), while rational torsion cosets have cap $6$ on $y^2=1+Lx^2-c^2x^4$ and cap $4$ on $y^2=(1-x^2)(1-c^2x^2)$ ($c^2\ne 1$).
\item[(b)] \emph{(AP Diagonal Theorem.)} For every rational same-sign arithmetic progression $P_i=P+iQ$ ($0\le i\le 6$) on $J:y^2=1+Lx^2-c^2x^4$ forming a rational Diophantine septuple (automatically with $Q$ of infinite order), the diagonal squares $1+a(nQ)^2$ are automatically rational squares for $n=1,2,3$ (and with $Q$ denoting the underlying generator, for $1\le n\le 6$ on $(Q,2Q,\dots,7Q)$, resp.\ $1\le n\le 12$ on $(Q,3Q,\dots,13Q)$), even though $1+a(Q)^2$ is independent of the $15$ generic translated-AP classes in the function field.
\item[(c)] \emph{(Exact genera, finiteness, fixed-curve exclusion, and density-$0$/Somos obstructions.)} For fixed $J$, the step curve cutting out the comparison classes up to $n=6$ (resp.\ $n=13$, even $n\le 24$) has genus $673$ on $J$ (resp.\ $798721$, $2510849$), rising to $1345$ (resp.\ $1597441$, $5021697$) with the forced diagonals; for a fixed infinite-order step~$Q$, the start curve in $P$ has genus $45057$ on $J$. By Faltings' theorem \cite{Faltings1983}, each fixed $J$ admits at most finitely many rational same-sign AP septuples. More generally, on a fixed curve $J$ no nonconstant family of septuples can arise from maps defined over $\QQ$ on a geometrically integral base of genus $\le 1$. Along any fixed infinite-order step, indices with $D_n$ in finitely many square classes have upper density~$0$, and the exact Somos-$4$ and Somos-$5$ recurrences satisfied by $D_n$ admit no formal squareness identity from independent seeds.
\end{enumerate}
\end{theorem}

\begin{theorem}[Auxiliary nontorsion curves, odd-place bound, and Edwards obstructions]\label{thm:aux-edwards}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Auxiliary nontorsion curves and uniform $A=\pm 3/5$ exclusion.)} On any same-sign AP septuple on $J:y^2=1+Lx^2-c^2x^4$ with $q=a(Q)$ and $S^2=1+q^2$, the diagonal curve $Y^2=X^3+c^2X$ carries the nontorsion point $(c^2x(Q)^2,c^2x(Q)S)$, excluding $c=\pm r^2,\pm 2r^2$. On the classical model $L=c^2-1$ with $A=x(Q)$ ($0<|A|<1$, $d_0=1-A^2$), two further auxiliary curves
\[
  Y^2=X(X+d_0)(X+d_0A^2), \qquad Y^2=X(X+1)(X-q^2)
\]
carry nontorsion rational points (using the gap-$3$ comparison in the second). In particular, $A=\pm 3/5$ is uniformly excluded for \emph{every} $c\in\QQ^\times$ (via the rank-$0$ curve $Y^2=X(X+9)(X+25)$).
\item[(b)] \emph{(Moving classical families and $\ge 6$ odd places.)} For any nonconstant classical rational-function family $(c(t),A(t),q(t))$ over $\QQ(t)$ yielding a same-sign AP septuple, every nonconstant member among $c,A,q$ has positive outside ramification over its respective four critical values. Moreover, the smooth cover $s^2=c(t)$ has genus at least~$2$, forcing $c(t)$ to have at least~$6$ geometric odd places on $\PP^1$ (counting $\infty$) and $\deg c(t)\ge 3$.
\item[(c)] \emph{(Edwards-curve obstructions.)} On the Edwards curve $U^2+V^2=1+dU^2V^2$ ($d=\pm c^2\notin\{0,1\}$) with coordinate $z=cUV$ (degree-$2$ quotient $J'$), rational torsion cosets have cap $6$ ($d<0$) or $4$ ($d>0$), even allowing arbitrary sign flips. For a same-sign AP on $J'$, the $21$ pairwise classes have exact function-field parity rank~$19$ (with verified half-divisor principality), fixed infinite-order step start genus $950273$ on $J'$ ($1900545$ upstairs), and no nonconstant family of septuples arises from $\QQ$-maps on a geometrically integral base of genus $\le 1$ into a fixed Edwards curve.
\end{enumerate}
\end{theorem}

\begin{theorem}[Separated abelian coordinates and line-free genus-$2$ Kummer quartics]\label{thm:abelian-kummer}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Descent of separated abelian coordinates.)} Let $A$ be a positive-dimensional abelian variety over a characteristic-zero field $k$, and let $a:A\dashrightarrow\PP^1$ be a nonconstant rational function that is \emph{separated} in the sense that the odd mixed prime support of $1+a(P)a(Q)$ on $A\times A$ is contained in inverse images of divisors under $P+Q$ or $P-Q$ (allowing arbitrary one-variable factors). Then $B=\mathrm{Stab}_A(a)$ has codimension~$1$ in $A$, and the function induced by $a$ on the elliptic curve $A/B$ has degree~$2$. In particular, no simple abelian surface admits a separated coordinate.
\item[(b)] \emph{(Genus-$2$ polar pairing and line-free Kummer quartic obstruction.)} On the generic reduced chart of $\Jac(H)$ for a smooth genus-$2$ curve $H:y^2=f(x)$ ($\deg f=5$, monic), the theta-incidence criterion on pairs of finite divisors with $\disc(A)\disc(B)\Res(A,B)\ne 0$ yields a canonical nondegenerate skew-symmetric $4\times 4$ pairing $J_0$ ($\det J_0=1$) on the Kummer coordinates $(1,s,p,w)$. For any $2$-torsion translation with rational matrix representative $M\in\mathrm{GL}_4(\QQ)$ satisfying $M^2=\lambda I_4$ ($\lambda\in\QQ^\times$) and $S=J_0M$ symmetric (explicitly realized on $y^2=x^5-x$ with $M^2=-4I_4$ and $\det S=16$), $\det S=\lambda^2>0$. Consequently, no seven distinct nonzero rationals $\{a_1,\dots,a_7\}$ can satisfy the off-diagonal match $r_ir_j(1+a_ia_j)=v_i^T S v_j$ ($i\ne j$, $r_i\in\QQ^\times$) for seven points $v_i\in\QQ^4\setminus\{0\}$ on the singular Kummer quartic $\mathcal{K}\subset\PP^3$: the determinant sign forces a totally isotropic $2$-plane in $(\QQ^6,S\oplus(-I_2))$ containing at least five of the seven vectors $(v_i,r_i,r_ia_i)$, placing five distinct points of $\mathcal{K}$ on a projective line, whereas the embedded singular Kummer quartic $\mathcal{K}\subset\PP^3$ of \emph{every} smooth genus-$2$ curve contains no projective line.
\end{enumerate}
\end{theorem}

\paragraph{Scope and non-claims.}
The general existence of a rational Diophantine septuple remains open. Each theorem above operates under its stated algebraic, geometric, or ramification hypotheses: Theorem~\ref{thm:quad}(c) does not classify higher-degree branch divisors outside the three-test $2$-descent criterion; Theorem~\ref{thm:heights-fibers} leaves open rational points on rank-$\ge 2$ arithmetic fibers (such as $c\in\{91/9,133/36,240/49\}$), moving families of rank $\ge 2$ or high ramification, and isolated rational points on high-genus necessary covers; Theorem~\ref{thm:jacobi}(c) relies on Faltings' theorem and is ineffective; and Theorem~\ref{thm:abelian-kummer} constrains separated scalar coordinates and positive-determinant $4\times 4$ Kummer pairings rather than arbitrary dependent theta specializations.

\paragraph{Exact symbolic and algebraic-rank verification.}
The companion \texttt{verify\_paper2.py} checks selected exact identities, factorizations, incidence ranks, genus computations, and integer inequalities. For the listed rational curves it checks both PARI \texttt{ellrank} bounds, torsion orders, and the supplied points (recorded in \texttt{verify\_paper2.log}, documented in Section~\ref{sec:verify}). The mathematical arguments in the text explain why these finite tests suffice where invoked. The script takes no manuscript or log as input, and no numerical height or analytic rank is used as evidence.

\section{Conventions and split-cubic \texorpdfstring{$2$}{2}-descent}\label{sec:prelim}

We collect two reusable lemmas invoked across Sections~\ref{sec:quad-const}--\ref{sec:abelian-kummer}.

\begin{lemma}[Commensurability, genus-$1$ maps, and multiquadratic covers]\label{lem:basic-tools}
\leavevmode
\begin{enumerate}
\item[(a)] Every rational map from a smooth complete curve to a proper curve extends to a morphism. Over $\QQ$, any endomorphism $f\in\End_\QQ(E)$ of an elliptic curve acts by a rational scalar $a/b$ ($\gcd(a,b)=1$) on a nonzero invariant rational differential, so $[b]f=[a]$ by separability, whence $b^2\deg f=a^2$ and $b=1$ (i.e.\ $\End_\QQ(E)=\ZZ$). Consequently, any two nonconstant $\QQ$-morphisms $\phi_1,\phi_2:C\to E$ from a smooth genus-$1$ curve $C$ (with or without a $\QQ$-rational point) have commensurable induced $\QQ$-homomorphisms $\Jac(C)\to E$: composing with dual isogenies and applying B\'ezout yields a single $\QQ$-homomorphism $\phi:\Jac(C)\to E$ and coprime integers $m,n$ such that, after a geometric identification of the torsor $C$ with its Jacobian, each map is a translate of the corresponding multiple of $\phi$.
\item[(b)] Let $C_0$ be a smooth projective curve of genus $g_0$ over $\CC$ and let $f_1,\dots,f_j\in\CC(C_0)^\times$ have $\FF_2$-independent classes in $\CC(C_0)^\times/(\CC(C_0)^\times)^2$ whose divisors have odd support on a union of $b$ geometric points. Then the connected normalization of the multiquadratic cover $C_0(\sqrt{f_1},\dots,\sqrt{f_j})$ has genus
\begin{equation}\label{eq:multiquad-genus}
  g = 1 + 2^{j-2}(4g_0 - 4 + b).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) follows from rigidity of abelian varieties, descent of the induced Jacobian homomorphism, and standard properties of dual isogenies \cite{Silverman2009}. For~(b), over each of the $b$ odd-support points, local units are squares in the completed local ring over $\CC$, so inertia has order~$2$ (contributing $2^{j-1}$ ramified points of index~$2$); Riemann--Hurwitz yields $2g-2=2^j(2g_0-2)+b\cdot 2^{j-1}$, giving~\eqref{eq:multiquad-genus}.
\end{proof}

\begin{lemma}[Split-cubic $2$-descent kernel]\label{lem:split-descent}
Let $E:Y^2=f(X)=(X-e_1)(X-e_2)(X-e_3)$ be an elliptic curve over a characteristic-zero field $k$ with distinct $e_1,e_2,e_3\in k$. Define $\delta=(\delta_1,\delta_2,\delta_3):E(k)\to (k^\times/(k^\times)^2)^3$ by $\delta(O)=(1,1,1)$ and $\delta_i(X,Y)=[X-e_i]$, replacing $X-e_i$ by $f'(e_i)$ when $X=e_i$. Then $\delta$ is a homomorphism with $\ker\delta=2E(k)$.
\end{lemma}

\begin{proof}
For a nonvertical line $Y=\ell(X)$ meeting $E$ in $P_1,P_2,P_3$, evaluating $f(X)-\ell(X)^2$ at $e_i$ gives $\prod_{m=1}^3(X_m-e_i)=\ell(e_i)^2$ when $\ell(e_i)\ne 0$; if $\ell(e_i)=0$ (say $X_1=e_i$), the other two factors satisfy $(X_2-e_i)(X_3-e_i)=f'(e_i)$ (including tangencies), so inserting $f'(e_i)$ gives $f'(e_i)^2$; vertical lines give inverse pairs. Thus $\delta$ is a homomorphism, and duplication gives $X(2P)-e_i=((X-e_i)^2-f'(e_i))^2/(4f(X))$ for $Y\ne 0$ (with $2P=O$ when $Y=0$), so $2E(k)\subset\ker\delta$. Conversely, if $(X_0,Y_0)\in\ker\delta$, pick $r_i\in k$ with $r_i^2=X_0-e_i$ (zero if $X_0=e_i$) and overall sign fixing $r_1r_2r_3=-Y_0$, and set $S=r_1r_2+r_1r_3+r_2r_3$. In the shifted abscissa $u=X-X_0$, the exact identity
\[
  \prod_{i=1}^3(u+r_i^2) - \big(r_1r_2r_3 - (r_1+r_2+r_3)u\big)^2 = u(u-S)^2
\]
shows that the $k$-rational line $Y=r_1r_2r_3-(r_1+r_2+r_3)(X-X_0)$ meets $E$ at $(X_0,-Y_0)$ and is tangent at $X=X_0+S$ (with triple intersection if $S=0$), whose ordinate $-\prod_{i<j}(r_i+r_j)$ is nonzero because the $e_i$ are distinct. Hence $(X_0,Y_0)\in 2E(k)$.
\end{proof}

\section{Constant-norm quadratic covers and \texorpdfstring{$2$}{2}-adic closure}\label{sec:quad-const}

Let $K=F(\sqrt{D})$ be a quadratic extension of $F=\QQ(C)$ with involution $\sigma$, and assume that the smooth projective curve $C_K$ with function field $K$ is geometrically integral over $\QQ$. Suppose $\{a,x_1,\sigma x_1,x_2,\sigma x_2,x_3,\sigma x_3\}\subset K^\times$ is a Diophantine septuple with $a\in F^\times$, $x_i\ne\sigma x_i$, and norms $n_i=x_i\sigma x_i\in F^\times$.

\subsection{Descent equations, fixed centres, and conditional branch degree}\label{subsec:branch}

If an element $u\in K^\times$ satisfies $u^2\in F^\times$, then $(u-\sigma u)(u+\sigma u)=0$, so either $\sigma u=u$ or $\sigma u=-u$. At a real-residue branch point of $K/F$, choosing a $\sigma$-anti-invariant uniformizer $\pi$ shows that an anti-invariant root of $1+x_i\sigma x_i$ cannot be regular (its reduction would vanish) and at a pole of order $k$ its leading term squared is $(-1)^k$ times a square while oddness forces odd $k$; hence $1+n_i\in(F^\times)^2$ whenever a real branch exists. For constant $n_i$, its nonzero edge root is algebraic over $\QQ$, hence rational by geometric integrality of $C_K$.

For each of the nine cross-pair or anchor-pair products $t\in\{x_ix_j,x_i\sigma x_j,ax_i\}$ with norm $N=t\sigma t\in\{n_in_j,a^2n_i\}$, let $U^2=1+t$, $V=\sigma U$, so $U,V\ne\pm 1$ (since $t\ne 0$). Setting $b=(1+U)(1+V)\ne 0$, $S=(b-N/b)/2$, and $P=(b+N/b)/2-1$ yields
\[
  (1+P)^2-S^2 = N, \qquad 4b^2(S^2-4P) = (b^2-N)^2-8b(b^2+N)+16b^2 =: B_N(b).
\]
Thus $B_N(b)=16b^2Dd^2$ and $U=S/2+d\sqrt{D}$ recovers the actual $t=U^2-1$ (allowing $d=0$), with quartic discriminant $\disc_b(B_N)=2^{16}N^4(1-N)$ (genus~$1$ for $N\ne 0,1$).

For an anchor-pair relation $x_i=p_i+q_i\sqrt{D}$ ($q_i\ne 0$) with $1+ax_i=(Z+R\sqrt{D})^2$, we have $2ZR=aq_i\ne 0$ and $Z^2+DR^2=A:=1+ap_i$. Over $k(z)$ with $k$ formally real, take $D$ geometrically nonsquare, $a\in k^\times$, $p_i,p_j\in k$, $q_i\ne 0$, and $q_j/q_i\in k^\times$. Then $D=4Z^2(A-Z^2)/(a^2q_i^2)$, so $Z$ is nonconstant and $A\ne 0$. Setting $M=a^2(1+p_j^2)(q_i/q_j)^2\ne 0$ gives modulo squares the two fixed-edge possibilities $G=M-4Z^2(A-Z^2)$ or $(A-Z^2)G$, of discriminants $2^{14}M(A^2-M)^2$ and $2^{16}AM^5(A^2-M)^2$. Unless $M=A^2$, the base line would dominate a curve of genus $1$ or $2$. Taking $j=i$ forces $2ap_i=a^2-1$; after applying $2ap=a^2-1$ to each centre, $p_j=p_i$ and $q_j=\pm q_i$ (repeating a pair); two distinct fixed anchors for one centre have product $-1$. (A single pair can satisfy all three edges in a split specialization, e.g.\ $a=2$, $p_i=3/4$, $Z=13/10$, width $117/100$.)

For any pair product $t=x_ix_j$ (or $ax_i$) with $N=t\sigma t\ne 0,1$, the two radicals $1+t$ and $1+N/t$ have disjoint $2$-point odd supports on $\PP^1_t$, so the degree-$4$ cover $C_N:U^2=1+t,V^2=1+N/t$ has genus~$1$ and maps with degree~$2$ to the elliptic curve
\[
  E_N:\; Y^2 = f_N(t) := t(t+1)(t+N)
\]
via $Y=tUV$. Translation by $H=(0,0)\in E_N[2]$ sends $(t,Y)\mapsto (N/t,-NY/t^2)$, so $\sigma A = H - A$ on $E_N$.

\begin{proof}[Proof of Theorem~\ref{thm:quad}(a)]
Assume $a,n_1,n_2,n_3\in\QQ^\times$ are constant and the nine classes $n_1,n_2,n_3$ and $1-N_r$ ($1\le r\le 6$) are $\FF_2$-independent in $\QQ^\times/(\QQ^\times)^2$. First, at any ramified place $v$ of $C_K\to C$, the $\sigma$-invariance of $v$ forces $v(x_i)=v(\sigma x_i)$; since $n_i=x_i\sigma x_i\in\QQ^\times$ is a unit at $v$, every $x_i$ is a unit at $v$ with coincident residue $c_i=\overline{x_i}=\overline{\sigma x_i}$ satisfying $c_i^2=n_i$. Thus the residue field $\kappa(v)$ contains $L=\QQ(\sqrt{n_1},\sqrt{n_2},\sqrt{n_3})$ of degree~$8$. Moreover, for each of the six products $P_r\in\{c_1c_2,c_1c_3,c_2c_3,ac_1,ac_2,ac_3\}$, the residue $1+P_r$ is nonzero (by independence of $N_r=P_r^2\ne 1$) and is a square in $\kappa(v)^\times$.

To prove $[\kappa(v):L]\ge 2^6$, consider any multiplicative relation $\prod_{r=1}^6(1+P_r)^{e_r}(1-P_r)^{f_r}\in (L^\times)^2$ ($e_r,f_r\in\{0,1\}$). Let $\tau_j\in\mathrm{Gal}(L/\QQ)$ negate $\sqrt{n_j}$ and fix the other two square roots ($j=1,2,3$). Every $P_r$ is negated by at least one $\tau_j$. Applying $\tau_j$ to the relation and multiplying by the original relation replaces each factor $(1+P_r)^{e_r}(1-P_r)^{f_r}$ whose $P_r$ is negated by $\tau_j$ with $(1-N_r)^{e_r+f_r}$ (modulo squares). Because the kernel of $\QQ^\times/(\QQ^\times)^2\to L^\times/(L^\times)^2$ is precisely $\langle n_1,n_2,n_3\rangle$ and the nine classes $n_i,1-N_r$ are independent, every coordinate negated by $\tau_j$ has $e_r=f_r$; varying $j\in\{1,2,3\}$ gives $e_r=f_r$ for all~$r$, leaving $\prod_r(1-N_r)^{e_r}\in (L^\times)^2$ and hence all $e_r=0$. By Kummer theory, adjoining the six $\sqrt{1+P_r}$ over $L$ has degree $2^6$, so $8\cdot 2^6=512\mid[\kappa(v):\QQ]$. Since the residue extension at a ramified place of a degree-$2$ map is trivial, every closed branch point of $C_K\to C$ has degree divisible by $512$. Writing $B$ for the branch divisor, Riemann--Hurwitz yields $2g(C_K)+2-4g(C)=\deg B\in 512\ZZ$. If the cover ramifies, then $g(C_K)\ge 2g(C)+255$. In particular, for $g(C)=0$ ramification is automatic, $512\mid (2g(C_K)+2)$, and $g(C_K)\ge 255$.

For local sharpness, take $a=8$, $(n_1,n_2,n_3)=(3,8,15)$ (so $1+n_i\in\{4,9,16\}$ are squares, and $N_r\in\{24,45,120,192,512,960\}$). Exact prime-parity computation confirms $\FF_2$-rank~$9$ for $\{3,8,15\}\cup\{1-N_r\}$. Over $\QQ(u)$ keeping $n_i=3,8,15$ and setting $a=8+u$, any square relation among the nine units would specialize at $u=0$ to one already excluded, proving generic independence in this one-parameter family. The eight sign choices of $(c_1,c_2,c_3)$ are distinguished by $a c_j$, and the $2^6$ independent square-root characters distinguish all $512$ conjugates of $\alpha=\sum_r\sqrt{1+P_r}$; its reciprocal minimal polynomial $D(z)$ normalized at $z=0$ has a single separable closed branch of degree~$512$ and no branch at $\infty$. In the completion at that branch, Hensel lifting supplies the residue field and setting $x_j=c_j(1+jw)/(1-jw)$ in an odd local parameter $w$ satisfies $x_j\sigma x_j=n_j$ and lifts all unit square edges (a local power-series solution, without asserting global maps). Exact PARI descent certifies that all six curves $E_{N_r}$ have algebraic rank~$1$, torsion order~$4$, explicit infinite-order witnesses $(3,18)$, $(-12,66)$, $(8,96)$, $(8,120)$, $(-64,1344)$, $(8,264)$, and pairwise distinct vectors of Frobenius traces at $(29,37,41,43)$, namely $(-2,2,10,-4)$, $(-2,-2,-6,0)$, $(6,6,-6,-12)$, $(-6,-10,-2,4)$, $(-6,-10,2,-8)$, and $(2,-2,-6,-4)$, ruling out rational isogenies among them. Furthermore, for any global configuration over $C_K$ whose six targets $E_{N_r}$ are pairwise nonisogenous and whose norm classes are independent modulo $\langle -1,D\rangle$, let $A,C$ be the points on $E_N$ obtained from $T=x_ix_j$ and $W=x_i\sigma x_j$ with their own radicals. By Lemma~\ref{lem:split-descent}, $N,-N,-1$ are nonsquares in $K$, the first torsion slot lies in $\langle[-1],[N]\rangle$, and $T,W$ have nonsquare norm $N$ with product class $[n_j]$ outside that span; hence the anti-invariant points $2A-H,2C-H$ on $E_N$ are independent of torsion and of each other, supplying two independent homomorphisms from $\Jac(C_K)$ per ordinary pair and one per anchor, giving a Jacobian dimension lower bound of $9$.
\end{proof}

\subsection{Exhaustion of constant-norm patterns in genus \texorpdfstring{$\le 1$}{<= 1}}\label{subsec:exhaustion}

\begin{lemma}[Constant-norm pattern reduction]\label{lem:constant-pattern}
Assume $n_1,n_2,n_3\in\QQ^\times$ are constant and $g(C_K)\le 1$ (allowing $a\in F^\times$ to vary). Then:
\begin{enumerate}
\item[(a)] Every $n_i$ satisfies $n_i\notin\{0,\pm 1\}$ and $1+n_i\in(\QQ^\times)^2$, and $g(C_K)=1$.
\item[(b)] The unordered triple $(n_1,n_2,n_3)$ must equal $(h,h,1/h)$ for some $h\in(\QQ^\times)^2\setminus\{1\}$ with $1+h\in(\QQ^\times)^2$.
\item[(c)] In this reciprocal pattern, any nonconstant anchor satisfies $\deg_C(a)\ge 10$ (equivalently $\deg_z(a)\ge 10$ when $F=\QQ(z)$), and no constant anchor exists whenever there are two conjugate pairs with $n_in_j\ne 1$ on a cover of genus $\le 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $K$ has exact field of constants $\QQ$ (as $C_K$ is geometrically integral over $\QQ$) and $x_i\ne\sigma x_i$, every $x_i$ is nonconstant and $1+n_i\in(\QQ^\times)^2$, so $n_i\notin\{0,\pm 1\}$. At least one pair $(i,j)$ is \emph{ordinary} (meaning $N=n_in_j\ne 1$); since $T=x_ix_j$ and $W=x_i\sigma x_j$ satisfy $TW=n_jx_i^2$, at least one of $T,W$ is nonconstant and gives a nonconstant morphism $C_K\to E_N$, forcing $g(C_K)=1$.

A nonconstant product map $A:C_K\to E_N$ satisfies $A\sigma=H-A$, so the linear part of $\sigma$ is $[-1]$. Hence $\sigma$ has four geometric fixed points (solving $[2]P=B_\sigma$ in any origin); take one as geometric origin on $C_K$. For each ordinary pair $(i,j)$ ($N=n_in_j\ne 1$), each nonconstant map $T,W:C_K\to E_N$ has the form $\phi+B$ where $\phi:\Jac(C_K)\to E_N$ is a $\QQ$-homomorphism and $2B=H=(0,0)$ (from $\sigma A=H-A$). Define the signed half-divisor $f_t=\frac{1}{2}\Div(t)$ on $C_K$: for $t=T$ (resp.\ $W$), $f_t$ takes value $+1$ on $\phi^{-1}(H-B)$ and $-1$ on $\phi^{-1}(-B)$ (and $0$ elsewhere), supported on a single coset of $\phi^{-1}(\langle H\rangle)$ of size $2\deg\phi$ inside torsion, with $f_t=0$ when $t$ is constant. Ordering the common index first in two pairs $(i,j)$ and $(i,k)$, we obtain $v_i:=\Div(x_i)=f_{T_{ij}}+f_{W_{ij}}=f_{T_{ik}}+f_{W_{ik}}$ and $v_j=f_{T_{ij}}-f_{W_{ij}}$.

Restrict to nonconstant terms in $f_{T_{ij}},f_{W_{ij}},f_{T_{ik}},f_{W_{ik}}$. By Lemma~\ref{lem:basic-tools}(a), the linear parts of two nonconstant maps in one pair are coprime multiples of a single homomorphism defined over $\QQ$. Decomposing the torsion cosets into $2$-primary and odd-order parts, for a fixed $2$-primary coordinate each signed indicator is a scalar multiple of the indicator of its odd kernel. Among at most four distinct odd kernels appearing in $f_{T_{ij}}+f_{W_{ij}}=f_{T_{ik}}+f_{W_{ik}}$, choose an inclusion-maximal one; its intersections with the others are proper subgroups of index $\ge 3$, and at most three proper subgroups of index $\ge 3$ all containing the identity cannot cover a group. Stripping maximal kernels inductively shows that if any odd kernel appears only on one side, its terms on that side must cancel, impossible since $v_i\ne 0$. Hence unequal odd kernels match pairwise across sides, forcing $v_j=\pm v_k$.

When all nonconstant terms share one odd kernel, coprime multipliers within a two-term pair are powers of $2$: for absolute multipliers $1,2^b$ ($b\ge 1$, hence degree ratio $4^b$), any shared support point with $\phi_1=\pm[2^b]\phi_2$ would give $B_1\mp 2^bB_2\in\langle H\rangle$, contradicting $2B_1=H\ne O$; for equal degrees ($b=0$), the second map is $\pm$ the first plus a $2$-torsion translation, where $O$ and $H$ force constant $x_j$ or $x_i$, and the other two $2$-torsion translates make the supports disjoint. Thus each nonconstant term has support size $d\cdot 4^b$ with common odd part of $d$, and a double sum has support size $d(1+4^b)$, where $1+4^b$ is $2$ at $b=0$ and strictly increasing with odd part $\ge 5$ for $b\ge 1$. A singleton already gives proportionality within that pair after reorientation, and against a double it forces equal degrees in the double. For two doubles, equality of odd parts forces the same $b$: if $b>0$, equality of the larger supports (distinct cosets of size $4^bd$ intersect in at most half, leaving symmetric difference $\ge 4^bd>2d$) and then of the signed indicators there forces matching summands, hence $v_j=\pm v_k$; if $b=0$, we conclude only that both pairs have equal degrees internally. Whenever $v_j=\pm v_k$, $x_j/x_k$ or $x_jx_k$ has zero divisor and is a constant in $\QQ^\times$; replacing $x_k$ by $\sigma x_k$ if needed gives proportional entries.

\emph{Proportional entries are impossible.} Three proportional entries $\lambda_1x,\lambda_2x,\lambda_3x$ impose even fibers of $x$ at six distinct nonzero values; the six fibers cost at least $3\deg x>2\deg x$ in ramification, impossible. After reorienting, assume exactly two proportional pairs $x,\lambda x$ ($\lambda\ne 1$) and $y$, with norms $n,\lambda^2n,m$. Neither $xy$ nor $x\sigma y$ can be constant, since the third pair would then also be proportional after reorientation. The first pair is ordinary since $\lambda n=\pm 1$ is impossible. Setting $t=xy$ ($N=nm$), the four radicands $(1+t,1+N/t,1+\lambda t,1+\lambda N/t)$ force even fibers over $\{0,\infty,-1,-1/\lambda,-N,-\lambda N\}$, which can have size at most~$4$; hence either $\lambda N=1$ or ($N=1,\lambda=-1$). In the case $N=1,\lambda=-1$, complementary division would make $t$ and $-t$ squares, impossible since $\iu\notin K$. In the other case $\lambda N=1$, we have $\lambda n=1/m$ and $m=(1+m)/(1+1/m)\in(\QQ^\times)^2$, and comparing the singleton from $(x,\lambda x)$ with the double from $(x,y)$ forces equal degrees of $T,W$ for the latter. The two non-collapsing $2$-torsion translates on $E_N$ give
\[
  W = -\frac{t+N}{t+1} \qquad\text{or}\qquad W = -N\frac{t+1}{t+N}.
\]
The first yields $x^2=tW/m=-Y^2/(m(t+1)^2)$, the negative of a nonzero square, impossible as $\iu\notin K$. In the second, $1+\lambda x^2$ has numerator $H(t)=m(t+N)-t(t+1)$ over $m(t+N)$, whose values at $\{0,-1,-N\}$ are $\{mN,m(N-1),N(1-N)\}$ (all nonzero), with no root at $\infty$. Since the isogeny is \'etale, the only branch values of $t$ lie in $\{0,-1,-N,\infty\}$, so squareness of $1+\lambda x^2$ forces $\disc_t(H)=(m-1)^2+4mN=0$. Then $1+n=1-(m-1)^2/(4m^2)=(3m-1)(m+1)/(4m^2)\in(\QQ^\times)^2$ with $m,m+1\in(\QQ^\times)^2$ forces $3m-1\in(\QQ^\times)^2$, giving a nontrivial rational solution to $3X^2=Y^2+Z^2$, impossible modulo~$9$.

\emph{Two or three ordinary pairs are impossible.} With no proportional entries, every ordinary pair meeting another must have equal degrees for $T,W$, so $W$ is one of the two translates above. Multiplying $1+W$ by $1+t$ (resp.\ $1+N/t$) forces $1-N\in(\QQ^\times)^2$. Writing $R_i=tW/N=x_i^2/n_i$ and $R_j=t/W=x_j^2/n_j$, the discriminants of the numerators of $R-v(t)$ ($v\in\{tW/N,t/W\}$) are proportional to $(R+1)^2-4LR$ with $(L_i,L_j)=(1/N,N)$ or $(N,1/N)$. All four old branch values map to $\{0,\infty\}$, while the two roots of $(R+1)^2-4LR$ are distinct and finite nonzero ($N\ne 0,1$), so the critical value set of $x_i^2/n_i$ determines $L_i\in\{N,1/N\}$ independently of the partner~$j$. Three ordinary edges would force $L_i=L_j=L_k$, yielding $N^2=1$ (impossible as $N\ne 1$ and $1-N=2$ is nonsquare). Two ordinary edges force $n_jn_k=1$ (so $n_j,n_k$ are nonzero squares since $1+n_j,1+1/n_j$ are squares); ordering $i$ first rules out the first translate since $x_i^2=-Y^2/(n_j(t+1)^2)$ is the negative of a nonzero square, impossible as $\iu\notin K$, forcing $L_i=N_{ij}=N_{ik}$, so $n_j=n_k=1$, impossible.

\emph{The remaining pattern $(h,h,1/h)$ and anchor degree.} Only one ordinary edge survives, forcing $(n_1,n_2,n_3)=(h,h,1/h)$ with $h,1+h\in(\QQ^\times)^2$, $h\ne 1$. Complementary division makes all four reciprocal products $x_ix_3,x_i\sigma x_3$ ($i=1,2$) squares, and multiplying opposite edges across the third pair makes $T=x_1x_2,W=x_1\sigma x_2$ squares in $K^\times$. Over $E_{h^2}$, adjoining $\sqrt{t},\sqrt{1+t}$ has geometric degree~$4$ (rank~$3$ on $\PP^1_t$ for $\{f_{h^2}(t),t,1+t\}$). Equal degrees for $T,W$ are excluded by the negative-square sign of $tW$ in both translates. For coprime multipliers $b>c\ge 1$, at least one is odd, so the common degree $d$ is divisible by~$4$, and the symmetric difference of the supports of $T,W$ has size at least $2d(4+1)\ge 40$ for $(2,1)$ and at least $2d(9-4)=40$ for $b\ge 3$. At every point of the symmetric difference, one of $x_1,\sigma x_1$ has a simple pole while the other is regular; a unit $a$ gives a simple pole in one of the two anchor radicands, so all these points lie in $\operatorname{supp}\Div(a)$, yielding $4\deg_C(a)=2\deg_{C_K}(a)\ge 40$ and hence $\deg_C(a)\ge 10$ (equivalently $\deg_z(a)\ge 10$ on $F=\QQ(z)$). Similarly, for two conjugate pairs with $n_in_j\ne 1$ on a cover of genus $\le 1$ and a constant anchor $a\in\QQ^\times$, parity at poles forces identical nonempty supports of $f_T$ and $f_W$; a singleton cannot have even orders, equal-degree maps related by $O,H$ collapse an entry, and the other translates have disjoint supports, contradiction.
\end{proof}

\subsection{Uniform \texorpdfstring{$2$}{2}-adic multiplication congruence and Artin--Schreier closure}\label{subsec:dyadic}

To close the remaining constant-norm reciprocal pattern $(h,h,1/h)$ of Lemma~\ref{lem:constant-pattern}(b), write the three pairs as $\{x,\sigma x\},\{y,\sigma y\},\{w,\sigma w\}$ with norms $x\sigma x=y\sigma y=h=r^2$ ($r\in\QQ^\times$, $h\ne 1$, $1+h\in(\QQ^\times)^2$) and $w\sigma w=1/h$. The four reciprocal products $p_0=wx,p_1=wy,p_2=w\sigma y,p_3=w\sigma x$ satisfy $\sigma p_i=1/p_i$ and $1+p_i=U_i^2$ ($U_i\in K^\times$). Setting $s_i=U_i/\sigma U_i$ gives $s_i^2=p_i$ and $s_i\sigma s_i=1$. At any geometric fixed point $P$ of $\sigma$, $v_P(s_i)=0$ gives $s_i(P)=\pm 1$, forcing $U_i^2(P)=2$ (hence $U_i$ is a unit at $P$, $\sqrt{2}\in\kappa(P)$, and $s_i(P)=1$). Thus $s_0s_3=s_1s_2$ (fixing signs at $P$), and conversely any four norm-$1$ canonical slopes with $s_0s_3=s_1s_2$ recover $w=s_0s_3/r$, $x=rs_0/s_3$, $y=rs_1/s_2$, with cross products $hu^{\pm 2},hv^{\pm 2}$ for $u=s_1/s_0,v=s_2/s_0$ ($u,v\ne 1$, $u\ne v^{\pm 1}$), subject to $1+s_i^2$ and $1+hu^{\pm 2},1+hv^{\pm 2}$ being nonzero squares and all entries remaining distinct.

Setting $p_i'=U_i+s_i-1$, we have $(U_i+s_i)(U_i-s_i)=1$ so $1+p_i'$ is invertible, $p_i'\ne 0$, $s_i=\frac{1}{2}((1+p_i')-(1+p_i')^{-1})$, and $\sigma p_i'=2/p_i'$. Writing $p_i'=f_i+g_i\sqrt{D}$ gives $g_i\ne 0$ (since $2\notin(F^\times)^2$) and $D=(f_i/g_i)^2-2(1/g_i)^2$, so $D$ is a norm from $F(\sqrt{2})$ (and conversely, for $D=u^2-2v^2$ with $v\ne 0$, $p'=(u+\sqrt{D})/v$ satisfies $\sigma p'=2/p'$).

For constant $h=r^2$, $1+r^2\in(\QQ^\times)^2$ forces $v_2(r)\notin\{0,1\}$ (as $1+j^2\equiv 2\pmod{8}$ and $1+4j^2\equiv 5\pmod{8}$ for odd $j$). Applying the same test to $1/r$, either $k=h$ or $k=1/h$ satisfies $v_2(k)\ge 4$ (for $k=1/h$, keeping the same $t$, $(t/r)^2(1+h/t^2)=1+t^2/h$ and $(rt)^{-2}(1+ht^2)=1+1/(ht^2)$). The curve $Z:L^2=1+kt^2, M^2=1+k/t^2$ has genus~$1$ (disjoint $2$-point odd supports, quartic discriminant $16k^2(1-k^2)^4$), with regular differential $dt/(tLM)$ and origin $O=(1,q,q)$ where $q=\sqrt{1+k}\equiv 1\pmod{4}$ is chosen by the binomial branch at $t=1$; choosing the second root as the conjugate of the first gives inversion $(t,L,M)\mapsto(1/t,M,L)$. Applying simultaneous rational sign changes to each pair of roots aligns both maps $u,v:C_K\to Z$ to send a chosen geometric fixed point $P$ to $O$. Letting $f,g:\Jac(C_K)\to Z$ be the induced Jacobian homomorphisms and pulling back along $Z\xrightarrow{f^\vee}\Jac(C_K)\xrightarrow{+P}C_K$ (defined over $\QQ(P)$ and intertwining inversion) yields integers $m=\deg f\ne 0$ and $[n]=gf^\vee\ne 0$ with $m\ne\pm n$. Put $t_j=t\circ[j]$; the four ratios $1,u,v,uv$ pull back to $1,t_m,t_n,t_mt_n$, respectively, on $Z$ over $\QQ(P)$.

\begin{lemma}[Uniform $2$-adic multiplication congruence]\label{lem:dyadic-mult}
Let $k\in\QQ^\times$ satisfy $v_2(k)\ge 4$, and let $L_0$ be a finite extension of $\QQ_2$ containing $\sqrt{2}$ (normalized with $v(2)=1$). On the restricted Laurent algebra $\mathcal{L}=L_0\langle t,t^{-1}\rangle$ (series with coefficients tending to~$0$ at both ends, equipped with the Gauss valuation extending $v$ with $v(t)=0$), the binomial branches $L=\sqrt{1+kt^2}$ and $M=\sqrt{1+k/t^2}$ lie in $\mathcal{L}^\times$, the field $L_0(Z)$ embeds into $\mathrm{Frac}(\mathcal{L})$, and for \emph{every} $N\in\ZZ$, in the Gauss valuation ring of $L_0(Z)$ we have
\begin{equation}\label{eq:mult-mod4}
  t\circ[N] \;\equiv\; t^N \pmod{4}.
\end{equation}
\end{lemma}

\begin{proof}
Since $v_2(k)\ge 4$ and $\binom{2l}{l}=2\binom{2l-1}{l-1}$, the coefficients $(-k/4)^l\binom{2l}{l}$ of $(1+kt^2)^{-1/2}$ have valuation $\ge 2l+1$ for $l\ge 1$, so $L^{\pm 1},M^{\pm 1}\in\mathcal{L}^\times$ and $L_0(Z)$ embeds injectively into $\mathrm{Frac}(\mathcal{L})$ (by geometric independence of the two radicals) without changing value group or residue field. Convolving $(LM)^{-1}=c_0+\sum_{j\ge 1}c_j(t^{2j}+t^{-2j})$ gives $c_0\equiv 1\pmod{2}$ and $v(c_j)\ge 2j+1$. Integrating termwise gives
\[
  G(t) = \sum_{j\ge 1}\frac{c_j}{2jc_0}(t^{2j}-t^{-2j}),
\]
whose coefficients have valuation $\ge 2j-v_2(j)\ge j+1$ (as $2^{j-1}\ge j$). Thus $G\in 4\mathcal{L}^\circ$ (the Gauss unit ball $\mathcal{L}^\circ$). Because $v_2(n!)\le n-1$, the exponential $W=t\exp(G(t))\in\mathcal{L}^\times$ converges, satisfies $W\equiv t\pmod{4}$, $W(1)=1$, and $d\log W=dt/(c_0tLM)$.

Every integral power $T\mapsto T^r$ ($r\in\ZZ$) is $1$-Lipschitz on norm-$1$ units with norm-$1$ inverse, so $G$ contracts differences by at least $2$ valuation units and $\exp$ is $1$-Lipschitz on $4\mathcal{L}^\circ$. By Banach fixed-point iteration on $T\mapsto w\exp(-G(T))$ inside $w+4\mathcal{L}^\circ$, $W$ has a unique compositional inverse $T(w)\equiv w\pmod{4}$ with $T(1)=1$. Expanding restricted Laurent series at $t=1$ in the formal parameter $u=t-1$ converges coefficientwise (by integral binomial expansions for all integral powers), respects composition of units with value~$1$ at $t=1$, and is injective on $\mathcal{L}$ (scaling a nonzero series to Gauss norm~$1$ reduces to a nonzero Laurent polynomial, whose translation at $1$ stays nonzero). In the formal germ at $O$, $[N]^*d\log W=N\,d\log W$ forces $W\circ[N]=W^N$ (characteristic zero, value~$1$ at $O$), hence $t\circ[N]=T(W^N)$. Writing the rational function $t\circ[N]$ as a quotient of polynomials in $t,t^{-1},L,M$ and clearing the nonzero denominator \emph{before} applying injectivity of formal expansion at $t=1$ yields the identity in $\mathcal{L}$ (even if the denominator vanishes at $O$), whence $t\circ[N]=T(W^N)\equiv W^N\equiv t^N\pmod{4}$ for every $N\in\ZZ$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quad}(b)]
By Lemma~\ref{lem:constant-pattern}, only the reciprocal pattern $(h,h,1/h)$ remains. Pull the four canonical slopes $s_0,s_1,s_2,s_3$ back to $Z$ over $L_0$, the completion at a $2$-adic place of $\QQ(P)$ (degree $\le 4$ over $\QQ_2$, containing $\QQ_2(\sqrt{2})$, ramification index $e\in\{2,4\}$, residue field $\FF_2$ when $e=4$, uniformizer $\pi$, $v(2)=1$). Since $s_i\sigma s_i=1$, inversion acts on the Gauss valuation ring and preserves $v$, so $v(s_i)=0$; also $\sigma p_i'=2/p_i'$ gives $v(p_i')=1/2$. Setting $\theta=\sqrt{2}\in L_0$ and $B_i=p_i'/\theta$ (a Gauss unit), we have
\[
  s_i = \frac{B_i(B_i+\theta)}{1+\theta B_i}.
\]
By Lemma~\ref{lem:dyadic-mult}, with $(N_i)=(0,m,n,m+n)$ (all four distinct) we have $s_i/s_0\equiv t^{N_i}\pmod{4}$, hence $s_i/s_0\equiv t^{N_i}\pmod{\pi^{2e}}$ in the Gauss ring of $L_0(Z)$. Since $s_i\equiv B_i^2\pmod{\pi}$, reducing gives $(A_i/A_0)^2=t^{N_i}$ for $A_i=\overline{B_i}\in\kappa(t)^\times$, so the order at $t=0$ forces every $N_i$ even. Put $h_i=N_i/2$ (four distinct integers). Then $A_i=t^{h_i}A_0$ by injectivity of Frobenius; lift $A_0$ to a unit $\widehat{A}_0$ and set $\widehat{A}_i=t^{h_i}\widehat{A}_0$.

If $e=2$, expanding $s_i/\widehat{A}_i^2\pmod{\pi^2}$ gives $1+\theta(A_i^{-1}-A_i)\pmod{\pi^2}$. Equality of all four ratios $s_i/\widehat{A}_i^2$ mod $\pi^2$ forces $L_i:=A_i+A_i^{-1}$ to take a single value for four distinct $A_i$, impossible since $A+A^{-1}=L$ has at most two roots.

Assume now $e=4$, so $\kappa=\FF_2$ and $\theta/\pi^2\equiv 1+\mu\pi\pmod{\pi^2}$ with $\mu\in\FF_2$. Integral rational-function lifts of $\FF_2(t)$ form a section mod $\pi^4$. Writing $B_i/\widehat{A}_i\equiv 1+\pi k_i\pmod{\pi^2}$ ($k_i\in\FF_2(t)$), clearing denominators modulo $\pi^4$ yields
\[
  \frac{s_i}{\widehat{A}_i^2} \equiv 1 + \pi^2(k_i^2+L_i) + \pi^3(k_i+\mu)L_i \pmod{\pi^4},
\]
independent of higher digits of $B_i/\widehat{A}_i$. Since $s_i/\widehat{A}_i^2\equiv s_0/\widehat{A}_0^2\pmod{\pi^8}$, the coefficients $H=k_i^2+L_i$ and $J=(k_i+\mu)L_i$ in $\FF_2(t)$ are independent of~$i$. Eliminating $k_i$ gives the cubic equation
\begin{equation}\label{eq:dyadic-cubic}
  L_i^3 + (H+\mu^2)L_i^2 + J^2 = 0 \qquad (i=0,1,2,3).
\end{equation}
Notice that the coefficient of $L_i^1$ vanishes (while the $L_i^2$ coefficient $H+\mu^2$ need not vanish: over $\FF_2(t)$, e.g.\ $\{1,t^2,t^2/(1+t^2)\}$ satisfies $XY+XZ+YZ=0$ with nonzero sum). Because all four values $L_i$ satisfy the single cubic~\eqref{eq:dyadic-cubic}, at least one value repeats among the four $L_i$, while the preimage size bound of at most two per value gives at least two distinct values among the four $A_i=t^{h_i}A_0$. Repetition forces $A_i=A_j^{-1}$ for some $i\ne j$, hence $A_0^2=t^{-(h_i+h_j)}$; parity of $t$-valuation makes $h_i+h_j$ even and $A_0=t^d$ a pure monomial. Thus each $A_i=t^{d_i}$ for four distinct integers $d_i$.

We claim the four values $L_i=t^{d_i}+t^{-d_i}$ cannot attain three distinct values $X,Y,Z$. Indeed, by Vi\`ete on~\eqref{eq:dyadic-cubic}, three distinct roots satisfy $XY+XZ+YZ=0$. If one root is $0$ (at $d_i=0$), the product of the other two is nonzero, contradiction; if all three are nonzero, they equal $t^{j_r}+t^{-j_r}$ for three distinct positive integers $j_1<j_2<j_3$, and the product $YZ$ of the two largest has unique highest Laurent term $t^{j_2+j_3}$, impossible. Hence the four $L_i$ attain \emph{exactly two} distinct values $X\ne Y$, each attained twice (so neither is $0$, whose sole preimage is $1$). This forces $\{d_0,d_1,d_2,d_3\}=\{\pm j,\pm l\}$ with distinct positive integers $j\ne l$, $X=t^j+t^{-j}$, $Y=t^l+t^{-l}$. Subtracting~\eqref{eq:dyadic-cubic} for $X$ and $Y$ gives $H=(X^2+XY+Y^2)/(X+Y)+\mu^2$.

Finally, use the exact monomial lifts $\widehat{A}_i=t^{d_i}$ and set $R=s_0/t^{2d_0}$, so $(R-1)/\theta$ is integral with residue~$H$. Changing a slope by $4a$ alters its square by $8a(s+2a)\equiv 0\pmod{8}$. For $S=t^{2j}$ (with actual slopes $s_+,s_-$ satisfying $s_\pm\equiv S^{\pm 1}R\pmod{4}$), the product $(1+s_+^2)(1+s_-^2)$ is congruent modulo~$8$ to
\[
  (1+S^2R^2)(1+S^{-2}R^2) = (1+R^2)^2 + (S-S^{-1})^2R^2.
\]
Dividing the product of the two actual square roots $U_+U_-$ by the unit $(S-S^{-1})R$ (whose residue is $X^2$) yields a unit $V$ satisfying
\[
  V^2 \;\equiv\; 1 + 4\left(\frac{1+R^2}{2R(S-S^{-1})}\right)^2 \pmod{8}.
\]
Writing $R=1+\theta h'$ gives $(1+R^2)/2=1+\theta h'+(h')^2$, integral with residue $1+H^2$. If $v(V-1)<1$ then $v(V+1)=v(V-1)$, contradicting $v(V^2-1)\ge 2$. Hence $V=1+2Z'$ with $Z'$ integral; dividing by~$4$ and reducing modulo~$\pi$ gives $\wp(\overline{Z'})=((1+H)/X)^4$, where $\wp(u)=u^2+u$ is the Artin--Schreier operator on $\FF_2(t)$. Repeating for $Y=t^l+t^{-l}$, using that Frobenius acts trivially modulo $\wp(\FF_2(t))$, summing the two classes, and subtracting $1/X=\wp(1/(1+t^j))$ and $1/Y=\wp(1/(1+t^l))$ leaves
\[
  1 + \frac{X}{Y} + \frac{Y}{X} \;\in\; \wp(\FF_2(t)).
\]
Dividing $j,l$ by their largest common power of~$2$ preserves the class modulo $\wp(\FF_2(t))$ via Frobenius. If $j,l$ have opposite parities, $X/Y+Y/X$ has odd pole order $|j-l|$ at $\infty$, impossible since every pole of $\wp(u)$ has even order. If $j,l$ are both odd (say $l>j$), then $X/Y=B^2$ with $B=t^{(l-j)/2}(1+t^j)/(1+t^l)$, so $1+X/Y+Y/X\equiv 1+B+B^{-1}\pmod{\wp(\FF_2(t))}$; at a primitive $l$-th root of unity over $\overline{\FF}_2$, $1+t^l$ vanishes simply while $1+t^j$ is nonzero, giving a simple geometric pole of $1+B+B^{-1}$, again impossible in $\wp(\FF_2(t))$. This contradiction completes the proof of Theorem~\ref{thm:quad}(b).
\end{proof}

\section{Moving-Pythagorean \texorpdfstring{$2$}{2}-descent and branch-test exclusions}\label{sec:quad-moving}

Now allow the reciprocal norm to move along the Pythagorean parametrization $h(z)=(A/B)^2$ over $F=\QQ(z)$, where
\[
  A = z^2-1, \qquad B = 2z, \qquad I = z^2+1, \qquad C_\pm = A\mp B = z^2\mp 2z-1,
\]
satisfying $A^2+B^2=I^2$ and $A^4-B^4=C_+C_-I^2$. Let $K=F(\sqrt{D(z)})$ with $g(C_K)\le 1$ ($C_K$ geometrically integral over $\QQ$), and suppose $\{x,\sigma x,y,\sigma y,w,\sigma w\}$ is a moving reciprocal-pair triple with $x\sigma x=y\sigma y=h$, $w\sigma w=1/h$, and $s_0,s_1,s_2,s_3\in K^\times$ the four canonical slopes as in Section~\ref{subsec:dyadic}. Removing square factors, every branch residue contains $\sqrt{2}$ by the row argument of Section~\ref{subsec:dyadic} (which uses only $\sigma p_i=1/p_i$). Hence $\infty$ and the rational points $0,\pm 1$ cannot branch, nor can the point with residue field $\QQ(\iu)$. Riemann--Hurwitz gives two or four geometric branches; we may thus take $D\in\QQ[z]$ squarefree of degree $2$ or $4$, coprime to $ABI$.

\begin{proposition}[Positive rank of the quadratic twist $E_D$]\label{prop:moving-twist}
Under the standing setup above ($D\in\QQ[z]$ squarefree of degree $2$ or $4$, coprime to $ABI$), $E_D:Y^2=X(X+DA^4)(X+DB^4)$ has $\rank E_D(F)\ge 1$.
\end{proposition}

\begin{proof}
Set $T=hu^2=\sigma(x)y$ ($u=s_1/s_0\notin\{\pm 1\}$), choose $U\in K^\times$ with $U^2=1+T$, and put $Q=(T,TU\sigma U)$ on $E_{h^2}:y^2=t(t+1)(t+h^2)$. Because $R=(h,h(1+h))$ satisfies $2R=H=(0,0)$ and $\sigma Q=H-Q$, the difference $Q-R$ is $\sigma$-anti-invariant; scaling coordinates by $(DB^4,D\sqrt{D}B^6)$ yields an $F$-rational point $P_u\in E_D(F)$ with the same torsion status over $K$. At a chosen branch $z_0$ of $D(z)=0$, $D$ is coprime to $ABI$ so $h$ and $1+h$ are nonzero units and all canonical slopes specialize to~$1$; hence $T=h$ in the residue field and $Q$ specializes to $R$, a smooth point of the original Weierstrass fiber $E_{h(z_0)^2}$, even when that fiber is nodal ($h(z_0)=1$). Since $T\ne h$ as functions (otherwise $u^2=1$, repeating entries), the chord joining $Q$ and $-R$ has numerator reducing to $2h(z_0)(1+h(z_0))\ne 0$ and vanishing denominator, so its sum $Q-R$ enters the formal group of the original cubic at~$O$ (before twisting). Because the residue characteristic is~$0$, multiplication by any nonzero integer $n$ has unit linear term on the formal group and cannot kill a nonzero point; hence $Q-R$ (and therefore $P_u\in E_D(F)$) has infinite order.
\end{proof}

\begin{proposition}[Global $2$-descent over $\QQ(z)$ and torsion criterion]\label{prop:moving-descent}
Under the standing setup above ($D\in\QQ[z]$ squarefree of degree $2$ or $4$, coprime to $ABI$), let $\delta=(\alpha_0,\alpha_A,\alpha_B)$ be the $2$-descent map $E_D(F)\to (F^\times/(F^\times)^2)^3$ of Lemma~\ref{lem:split-descent} attached to $(0,-DA^4,-DB^4)$.
\begin{enumerate}
\item[(a)] Every coset in $E_D(F)/E_D(F)[2]$ has a unique representative whose slot vector is \emph{normalized} at a chosen irreducible factor $F_1\mid D$ (so $v_{F_1}(\alpha_0)$ and $v_{F_1}(\alpha_A)$ are both even). Its prime support lies inside the finite set of factors of $ABC_+C_-ID$. At a place off $D$ where exactly two roots collide ($q\mid ABC_+C_-I$ with $q\nmid D$), the unit class of the unpaired slot is $1$ or the corresponding difference from the unpaired root ($D$ at $A$ for $\alpha_B$ and at $B$ for $\alpha_A$; $-D$ at $C_+C_-I$ for $\alpha_0$), and odd valuations in the colliding pair of slots force the second choice; the same holds at $z=\infty$ after rescaling $A,B$ by $z^2$, $D$ by $z^{\deg D}$, and $X$ by $z^{8+\deg D}$.
\item[(b)] If every normalized slot vector is trivial, then $E_D(F)=E_D[2]+2E_D(F)$ and $\rank E_D(F)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a)} At $F_1\mid D$ (where $A,B$ are units), the parity columns of the $2$-torsion points $(0,0)$ and $(-DA^4,0)$ in the first two slots are $(0,1)$ and $(1,*)$ (determinant $-1$, independent of collision with $C_\pm$), so every point has a unique $2$-torsion translate normalized at $F_1$. For a normalized nonzero point $(X,Y)$, $v_{F_1}(X)$ cannot be positive even (which would force $v_{F_1}(X+DA^4)=1$, odd); at $v_{F_1}(X)\le 0$, all three factors have equal leading term and their product being a square forces that leading class to be a square. Away from $D$, poles have even order with square leading term, and any unique vanishing factor has even order. At a double collision of two roots off $D$, odd valuations occur together in the colliding pair of slots and the unpaired root difference supplies the stated classes ($1,D$ at $z=\pm 1$ for $\alpha_B$ and at $z=0,\infty$ for $\alpha_A$, and $1,-D$ at $C_\pm,I$ for $\alpha_0$).

\emph{(b)} If $E_D(F)=E_D[2]+2E_D(F)$, iterating after doubling gives $2E_D(F)\subset\bigcap_{n\ge 1}2^nE_D(F)$. At any good specialization $z_0\in\QQ$, specialization is a homomorphism $E_D(F)\to E_{D(z_0)}(\QQ)$ by proper smooth reduction, so twice each specialized point has arbitrarily deep $2^n$-halves in $E_{D(z_0)}(\QQ)$. On a fixed good cubic $Y^2=X(X+a)(X+b)$, the duplication forms have dehomogenized resultant $256(ab)^4(a-b)^4\ne 0$ and numerator nonzero at $\infty$, so B\'ezout bounds their gcd and compactness on the real boundary yields $H(2P)\ge C_0H(P)^4$ ($C_0>0$); thus all $2^n$-halves of a fixed point have uniformly bounded log height (by $\sum 4^{-j}=1/3$). Since a bounded-height set of rational abscissas is finite, a half repeats at two depths, forcing every good specialization to be torsion. Picking one good integer $z_0$ and two distinct good primes $p_1,p_2$ avoiding coefficient denominators, prime-to-$p_i$ torsion injects at $p_i$ for all integers $z\equiv z_0\pmod{p_1p_2}$, so the product of the two reduction orders kills the specialization at infinitely many rational parameters, forcing the point itself to be torsion in $E_D(F)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quad}(c)]
First consider the translated/scaled conic $D_b(z)=\lambda(2-(z-b)^2)$ ($\lambda\in\QQ^\times$, $b\in\QQ$). By Section~\ref{subsec:dyadic}, existence of a single reciprocal row forces $D_b$ to be a norm from $F(\sqrt{2})$. The unscaled factor $2-(z-b)^2$ is itself a norm from $F(\sqrt{2})$ because $v^2-2$ is a norm and $-1=N_{\QQ(\sqrt{2})/\QQ}(1+\sqrt{2})$; evaluating the quotient away from poles descends the norm condition to the constant $\lambda$, whence $v_3(\lambda)$ is even (anisotropy of $X^2-2Y^2\bmod 3$). Applying Proposition~\ref{prop:moving-descent}(a) with $F_1=D_b$, degree parity of $\alpha_A$ equates the exponents at $\pm 1$ (since all other finite candidates are quadratic), and $\alpha_0$ then equates the exponents at $0,\infty$. Thus the three normalized slots take the form
\[
  \alpha_0 = c A^i z^j, \qquad \alpha_A = d A^i C_+^k C_-^l I^m, \qquad \alpha_B = cd z^j C_+^k C_-^l I^m
\]
($c,d\in\QQ^\times/(\QQ^\times)^2$, $i,j,k,l,m\in\{0,1\}$, setting $k=0$ or $l=0$ if $D_b$ coincides with $C_+$ or $C_-$). Computing resultants gives $\Res_z(A,D_b)=\lambda^2(b^4-6b^2+1)$ and $\Res_z(I,D_b)=\lambda^2(b^4-2b^2+9)$. Writing $X=\epsilon b^2$, $Y=bW$ for the three auxiliary equations $W^2=\epsilon b^4+\alpha b^2+\epsilon\beta$ ($\epsilon=+,-,+$ for $b\ne 0$), exact PARI descent certifies that $Y^2=X(X^2-6X+1)$, $Y^2=X(X^2+6X+1)$, and $Y^2=X(X^2-2X+9)$ all have algebraic rank~$0$ with finite torsion abscissas $\{0\}$, $\{-1,0\}$, and $\{0,3\}$ respectively; hence $D_b(1)D_b(-1)$ can be a square up to sign only at $b\in\{0,\pm 1\}$, and $N_{\QQ(\iu)/\QQ}(D_b(\iu))$ is a square only at $b=0$ (as $3$ is nonsquare).

\emph{Generic $b\notin\{0,\pm 1\}$.} At $z=\pm 1$, the two $\alpha_B$ evaluations have equal class modulo sign, so at least one is a square, forcing $i=0$. At $z=\iu$, the norm of $\alpha_0$ is a square while $N_{\QQ(\iu)/\QQ}(D_b(\iu))$ is nonsquare, forcing $m=0$ and $c\iu^j$ to be a square in $\QQ(\iu)$, whence $c\sim\pm 2^j$; the square $\alpha_B$ evaluation gives $cd2^{k+l}\sim\pm 1$. If $j=1$, the branch norm forces $b^2-2$ to be a square, whence $v_2(b)<0$ (by residues mod~$8$); $\alpha_A$ at $\infty$ and $0$ gives $d\sim-\lambda$ and $(-1)^{k+l}d\sim\lambda(2-b^2)$, so $k+l$ is even and $v_2(\lambda)$ is odd, yet the negative $\alpha_B$ evaluation has even $2$-adic valuation while $D_b(\pm 1)$ has odd valuation $v_2(\lambda)+2v_2(b)$, contradiction. Thus $j=0$, and positivity at the branch gives $c\sim 1$. If $C_s$ ($s\in\{\pm 1\}$) is active, $-D_b(s+\sqrt{2})$ is a square whose norm (removing $\lambda^2$) is $(b-s)^2((b-s)^2-8)$, forcing $(b-s)^2>8$, $\lambda>0$, and $C_s(b\pm\sqrt{2})>0$, whence $d>0$ at the branch and $d\sim 1$ at $\infty$; neither $k=l=1$ (two negative $\alpha_B$ evaluations) nor $k+l=1$ ($d\sim\pm 2$) is possible, leaving $k=l=0$ and $d\sim 1$.

\emph{Special shifts $b\in\{0,\pm 1\}$.} At $b=0$, $A=1$ at the branch and the opposite signs of $z=\pm\sqrt{2}$ force $j=0$ and $c>0$; at $C_\pm$, the norm $-7$ has class neither $1$ nor $-4$, forcing $k=l=0$. If $i=1$, the evaluations at $\pm 1$ force $d$ and $\lambda$ to have the same sign, which at $\infty$ forces both positive ($d\sim 1,\lambda>0$), contradicting the negative evaluation at $0$ ($-d\in\{1,2\lambda\}$). Thus $i=0$, intersecting the two choices $\{1,-\lambda\}$ and $\{1,2\lambda\}$ gives $d\sim 1$, and a positive rational scalar becoming square in $\QQ(\sqrt{2})$ has class $1$ or $2$. At $z=\iu$, $-3\lambda$ has odd valuation at the inert prime $3$ (since $v_3(\lambda)$ is even), forcing $m=0$ and $c\sim 1$. At $b=1$, $D_1=-\lambda C_+$ ($k=0$) and $A=2z$ at the branch force $i=j$ and $c>0$; the Gaussian check at $\iu$ forces $m=0$ and $c\sim 1$. If $i=j=1$, opposite signs force $l=0$ and contradict $2\lambda\sim-\lambda$; if $i=j=0$, the norm $-16$ excludes $l=1$ and opposite signs at $\pm 1$ force $d\sim 1$. Substituting $z\mapsto -z$ handles $b=-1$. By Propositions~\ref{prop:moving-twist} and~\ref{prop:moving-descent}(b), every $D_b$ is excluded.

\emph{General degree-$2$/$4$ branch test.} Because every branch residue contains $\sqrt{2}$, all closed branch degrees are even (excluding $\infty$), so for $g(C_K)\le 1$ a squarefree $D$ coprime to $ABC_+C_-I$ factors as $D=\lambda F_1F_2$, with $F_2=1$ in the one-factor case (degree $2$ or $4$) and $F_1,F_2$ irreducible quadratics in the two-factor case. At $\infty$ evaluate polynomials by leading coefficient, and work modulo sign and squares for the first two tests. For each $(x,y)\in\{(0,\infty),(1,-1)\}$, require:
\begin{enumerate}
\item[(i)] $[D(x)D(y)]\ne 1$, and
\item[(ii)] if $F_2\ne 1$, $[F_2(x)F_2(y)]\notin\langle[D(x)],[D(y)]\rangle$;
\item[(iii)] require $N_{\QQ(\iu)/\QQ}(D(\iu))$ to be nonsquare and, if the residue field at $F_1$ contains $\iu$, require $N_{\QQ(\sqrt{2})/\QQ}(D(1+\sqrt{2}))$ to be nonsquare as well.
\end{enumerate}
Normalizing at $F_1$, the extra factors in the three slots are $F_2^p,F_2^q,F_2^{p+q}$. Test~(ii) applied to the two unpaired ratios gives $q=p+q=0$ in $\FF_2$. Test~(i) forces a square choice in each pair and hence $i=j=0$. At $\iu$, test~(iii) gives $m=0$ and $c\sim\pm 1$. The square choices give $d\sim\pm 1$, then $k+l$ even and $d\sim 1$. If $k=l=1$, they force $c\sim -1$, impossible at the branch unless it contains $\iu$, in which case the extra norm test in~(iii) excludes the forced class at $C_+$. Thus $k=l=0$ and $c\sim 1$, giving $\rank E_D(F)=0$.

For $D(z)=(2-(z-5)^2)(2-(z-19/3)^2)$, use the unscaled conics $F_1=2-(z-5)^2$, $F_2=18-(3z-19)^2$, $D=F_1F_2/9$; their leading coefficients are $-1,-9$ (both trivial modulo sign and squares), the negative evaluations with signs removed at $0$ and $\pm 1$ are $(23,343)$ (rank~$2$) and $(14,34,238,466)$ (rank~$4$)---which here imply both~(i) and~(ii)---and the norms of $9D$ at $C_+,C_-,I$ are $6029312,201003264,72738368$ (all nonzero nonsquares), certifying $\rank E_D(F)=0$ and exclusion. By contrast, setting $l=c-b$, $U=z-(b+c)/2$, $p=-l^2/2-4$, $q=l^2/4-2$, and $X=2(V+U^2)+p$ gives $X(X+l^2)(X+8)-(2UX)^2=4X(V^2-U^4-pU^2-q^2)$, so for $l=4/3$ the splitting quartic $V^2=D(z)$ maps birationally via $(X',Y')=(9X,27\cdot 2UX)$ (with inverse $U=Y'/(6X')$, $V=(X'/9-p)/2-U^2$ on $X'\ne 0$) to $Y'^2=X'(X'+16)(X'+72)$, which has algebraic rank~$1$ with infinite-order point $(9,135)$ yielding $U=5/2$, $V=-119/36$, $z=49/6$, and $D(49/6)=(119/36)^2$ (infinitely many split rational fibers despite $\rank E_D(F)=0$).
\end{proof}

\section{Constant-product reciprocal-pair lattice and switched K3 surfaces}\label{sec:lattice-k3}

Throughout Sections~\ref{sec:lattice-k3}--\ref{sec:heights-fibers}, fix $c\in\QQ^\times\setminus\{\pm 1\}$ (or a nonconstant $c\in\QQ(C)$) with $1+c=r^2\ne 0$. Consider three constant-product pairs $\{x_i,c/x_i\}$ ($i=1,2,3$) with distinct nonzero entries ($x_i^2\ne c$, $x_i\ne x_j$, and $x_ix_j\ne c$ for $i\ne j$) and an optional seventh entry $w\in\QQ^\times$ distinct from all six.

\subsection{Algebraic decoupling, regularity, and everywhere local solubility}\label{subsec:decoupling}

Set $E_c:Y^2=X(X+1)(X+c^2)$, with $T=(c,c(c+1))\in E_c(\QQ)$ and $D=2T=(0,0)$. Over the ground field $F$, put $A_c=\ker\delta_{-1}\le E_c(F)$, using the root and infinity conventions of Lemma~\ref{lem:split-descent}. It is the image of the pointed double cover obtained by adjoining $\sqrt{X+1}$, since $\Div(X+1)=2[(-1,0)]-2[O]$ has nonprincipal half and the leading coefficient at $O$ is a square. A \emph{usable argument} $t\in F^\times$ is finite, nonzero, and satisfies $1+ct,1+c/t\in(F^\times)^2$; equivalently, $ct$ is the abscissa of a point of $A_c\setminus E_c[2]$ (in normalized coordinate $t=X/c$, translation by $D$ sends $t\mapsto 1/t$, and $T$ has $t=1$). A \emph{triangle} consists of three usable arguments different from~$1$ whose product is~$1$ (repetitions among arguments are allowed). For any two pairs $\{x,c/x\}$ and $\{y,c/y\}$ ($x^2,y^2\ne c$, $x\ne y$, $xy\ne c$), the four pairwise square conditions $1+xy,1+c^2/(xy),1+cx/y,1+cy/x\in(F^\times)^2$ hold if and only if $t=xy/c$ and $u=x/y$ are usable arguments.

\begin{proof}[Proof of Theorem~\ref{thm:lattice-k3}(a)--(b)]
\emph{(a)} Lifting usable arguments $(t,u)=(xy/c,x/y)$ to $(x,y)$ via $x^2=ctu$, $y=ct/x$ requires $ctu\in(F^\times)^2$ together with the open distinctness filters $t,u,tu\ne 1$ and $t\ne u$ (for example, $c=9/16$ and $t=u=1$ satisfy all scalar square tests while collapsing entries). For three pairs $\{x_i,c/x_i\}_{i=1}^3$, define four labels $(b_0,b_1,b_2,b_3)=(1,x_1x_2/c,x_1x_3/c,x_2x_3/c)$; their six pairwise ratios up to inversion are precisely the six normalized arguments $\{x_ix_j/c,x_i/x_j\}$, and every triple of ratios around a triangle has product~$1$ after orientation. Conversely, four labels $(1,b_1,b_2,b_3)$ lift to three pairs if and only if $cb_1b_2b_3\in(F^\times)^2$ (via $x_1^2=cb_1b_2/b_3$, $x_i=cb_{i-1}/x_1$) and the resulting six entries are distinct and nonzero.

For our polynomial tests put
\[
  R_4(a,b,c,d)=(a+b-c-d)^2-4(1+ab)(1+cd),
\]
\[
  R_5(a,b,c,d,e)=(a+b+c+2abc+abcde-d-e)^2-4(1+ab)(1+ac)(1+bc)(1+de).
\]
Put $K=(1+c)^2/c$. Direct expansion gives $R_4(x,c/x,y,c/y)=c\big((t-1)^2(u-1)^2-4Ktu\big)/(tu)$. On $E_c$ in normalized coordinate $t=X/c$ with $g(t)=t(t^2+(c+c^{-1})t+1)$, the abscissas of $P\pm Q$ have midpoint $((t+u)(tu+1)+2(c+c^{-1})tu)/(t-u)^2$ and product $((tu-1)/(t-u))^2$. Specializing $u=1$ (i.e.\ $Q=T$) yields the quadratic $(t-1)^2(u^2-2\mathrm{mid}(t,1)\,u+1)=(t-1)^2(u-1)^2-4Ktu$, proving that $R_4=0$ holds if and only if $u=t(P+T)$ or $t(P-T)$ for $t(P)=t$ (equivalently, the two points on $E_c$ differ by $\pm T$ after choices of signs). At $c=21/4$, the integral model $Y^2=X(X+16)(X+441)$ (scaling $X,Y$ by $16,64$) carries $P=(2100,106260)$, whose first and doubled abscissas give the non-regular rational Diophantine quadruple $(6552/253,\allowbreak 253/1248,\allowbreak 6325/1248,\allowbreak 6552/6325)$ with $R_4=26350224879741/108175210000\ne 0$.

When $c=m^2$ ($m\ne 0,\pm 1$, $1+m^2=r^2$) and $w=m$, $x_i=ms_i^2$, the $21$ products have exponent vectors yielding $3$ copies of $m^2$ and one copy each of $m^2s_i^{\pm 2},m^2(s_is_j)^{\pm 2},m^2(s_i/s_j)^{\pm 2}$; thus all $21$ edges are nonzero squares if and only if the nine abscissas $X=m^2s^2$ ($s\in\{s_i,s_is_j,s_i/s_j\}$) satisfy $1+m^2s^2,m^2+s^2\in(\QQ^\times)^2$ (equivalently, lie in $2E_{m^2}(\QQ)$ by Lemma~\ref{lem:split-descent}, as all three slots vanish), subject to the open distinctness filters. Evaluating $R_4$ and $R_5$ across all $\binom{7}{4}=35$ quadruples and $\binom{7}{5}=21$ quintuples at the test configurations $(m=3/4,\;s=(2,3,5))$ and $(c=91/9,\;w=11,\;x=(2,3,5))$ yields $35/35$ and $21/21$ nonzero values, proving generic non-regularity in both parameter spaces.

\emph{(b)} For $c=m^2$ with $1+m^2=r^2\in(\QQ^\times)^2$, every one of the $18$ quadratic factors $1+m^2u^2$ and $m^2+u^2$ ($u\in\{s_i,s_is_j,s_i/s_j\}$) specializes at $s_1=s_2=s_3=1$ to the nonzero square $r^2$. Over any completion $\QQ_v$ ($v=\infty$ or prime $p$), dividing by $r^2$ gives $1+\delta_j$, which is a square whenever $v_p(\delta_j)>2v_p(2)$ (or $|\delta_j|<1$ over $\RR$). Choosing distinct $s_1,s_2,s_3$ in a sufficiently small $v$-adic relative neighborhood of~$1$ (accounting for $v_p(m)$ and $v_p(r)$) outside the finite union of proper equality loci produces a local solution in $\QQ_v$. For general $c$ with $1+c=r^2$ and any $w\in\QQ_v^\times$, taking $x_j=wL^2(1+j/L)$ ($j=1,2,3$) with $|L|_v$ sufficiently large makes all large products asymptotically square ($w^2L^4$, $w^2L^2$), the radicands of the mixed products tend to $1+c=r^2$, and those of the small products tend to~$1$, yielding distinct local solutions over every $\QQ_v$.
\end{proof}

\subsection{Necessary projection covers and switched Picard-\texorpdfstring{$20$}{20} elliptic K3 surfaces}\label{subsec:switched-k3}

Let $p,q$ be two usable labels relative to~$1$, and set $\rho=q/p$, $A=cp$, $B=cq$; in the square model put $d'=s_1/s_2$, reserving $w$ for the seventh entry. Under nonzero parameters, the open distinctness filters, $1+A,1+B\in(\QQ^\times)^2$ in row~1, $\rho\ne 1$, and $d'\ne\pm 1$, adjoining square roots of the listed rational functions to the moving line yields seven one-variable \emph{necessary covers} of the $6+1$ system; applying Lemma~\ref{lem:basic-tools}(b) on a smooth geometric component gives the exact invariants $(j,b,g)$ in Table~\ref{tab:projections}.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Geometric component invariants $(j,b,g)$ of the seven one-variable necessary covers of the $6+1$ reciprocal-pair system.}
\label{tab:projections}
\begin{tabular}{@{}lll@{}}
\toprule
Moving variable and adjoined radicals & Generic $(j,b,g)$ & Exceptional $(j,b,g)$ \\
\midrule
$c$ ($A,B$ fixed): $1+c,\,1+c\rho,\,1+c/\rho,\,1+c^2/A,\,1+c^2/B$ & $(5,8,33)$ & $(5,7,25),\; (4,7,13)$ \\
$m$ ($s_1,s_2$ fixed): $1+(ms_1^is_2^j)^2$ ($-1\le i,j\le 1$) & $(9,18,1793)$ & $(7,14,321)$ \\
$c$ ($\rho$ fixed): $1+c,\,1+c\rho,\,1+c/\rho$ & $(3,4,1)$ & $(2,3,0)$ \\
$p$ ($c,\rho$ fixed): $1+cz$ ($z=p,1/p,\rho p,1/(\rho p)$) & $(4,6,9)$ & $(4,5,5)$ \\
$m$ ($d'$ fixed): $1+m^2,\,1+(md')^2,\,1+(m/d')^2$ & $(3,6,5)$ & none \\
$s_2$ ($m,d'$ fixed): $1+(mz)^2$ ($z=s_2,d's_2,d's_2^2$ and inv.) & $(6,16,193)$ & $(5,14,81)$ \\
$w$ ($a_1,\dots,a_6$ fixed): $1+wa_i$ ($1\le i\le 6$) & $(6,7,49)$ & none \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:lattice-k3}(c)]
For Table~\ref{tab:projections}: in row~1, $\rho=B/A\ne 1$ and the quadratic roots have modulus $<1$ when real (as $-1<A,B$ when negative), so at most one of $-\rho,-1/\rho$ collides with them (giving $b=7,g=25$), and at $\rho=-1$ two linear classes merge ($j=4,b=7,g=13$). In row~2, square or inverse-square relations up to sign $|s_1|^i|s_2|^j=1$ ($|i|,|j|\le 2$) reduce $9$ classes to $7$ ($b=14,g=321$). Row~3 has a common pole at $\infty$ for the moving linear polynomials ($\rho=-1$ collapses to a conic containing the boundary point over $c=0$), while row~4 has $0,\infty$ as poles for the reciprocal arguments (and $\rho=c^{\pm 2}$ leaves $j=4,b=5,g=5$). In rows 5--6 ($d'\ne 0,\pm 1$, $m^2\ne 1$), collisions at $d'=\pm m^{\pm 2}$ reduce $(6,16,193)$ to $(5,14,81)$. In row~7, the six affine-linear radicals $1+wa_i$ have six distinct finite roots and common pole $\infty$, giving $(6,7,49)$ (already ruling out a moving seventh on a fixed-parameter base of genus $\le 1$).

Now fix a single moving ratio $t=b_1$ (row~3) and view $z=c$ as the abscissa of the switched elliptic surface
\[
  J_t:\; y^2 = (z+1)(z+t)(z+1/t) = z^3 + Lz^2 + Lz + 1 \qquad (L=1+t+1/t).
\]
By Lemma~\ref{lem:split-descent}, $P=(0,1)\in J_t(\QQ(t))$ has $2$-descent slots $(1,t,t)$; an admissible $z=c$ (requiring $1+c,1+ct,1+c/t\in\square$) has the exact same slots $(1,t,t)$ (since $z+t=t(1+z/t)$ and $z+1/t=(1+tz)/t$). The slot quotients pull back to squares under $H\mapsto P+2H$, hence this degree-$4$ map realizes the connected cover by equality of degrees. Setting $t=s^2$ kills the slot~$t$ and produces the quadratic base change $J_{s^2}$.

We compute the Kodaira fibers and Mordell--Weil lattices of $J_t$ and $J_{s^2}$ following \cite[\S\S 5--7, 11]{SchuttShioda2010}. For $J_t$, $\Delta/16=(t-1)^6(t+1)^2/t^4$ and $c_4/16=(t-1)^2(t^2+t+1)/t^2$. Rescaling $(z,y)$ by $(t^2,t^3)$ at $t=0$ (and symmetrically at $t=\infty$) gives minimal valuation orders $(\ord\Delta,\ord c_4)=(8,2)$, while at $t=1,-1$ they are $(6,2)$ and $(2,0)$; hence the singular fibers are $2I_2^*+I_0^*+I_2$ (Euler sum $2\cdot 8+6+2=24$, $\chi=2$, K3 surface, trivial lattice rank $2+2\cdot 6+4+1=19$). Under $t=s^2$, the minimal zero/infinity chart $(z+s^2)(z+s^4)(z+1)$ has orders $(4,0)$, giving singular fibers $2I_4+2I_0^*+2I_2$ (Euler sum $24$, K3 surface, trivial lattice rank $2+2\cdot 3+2\cdot 4+2\cdot 1=18$).

On $J_{s^2}$, the sections $P=(0,1)$ and $Q=(1,\sqrt{2}(s+1/s))$ avoid $O$ in every minimal chart; at each $I_4$ ($s=0,\infty$), the centered abscissas $s^2z+(s^2+s^4)/2$ have order~$2$ (component distance~$2$), at $s=\pm 1$ both are smooth, and at $s=\pm\iu$ only $Q$ hits the node. Thus the Shioda--Tate height pairings are $\langle P,P\rangle=4-2(2\cdot 2/4)=2$, $\langle Q,Q\rangle=4-2(1)-2(1/2)=1$, and $\langle P,Q\rangle=0$ (conjugation negates $Q$). Since $h^{1,1}=20$, both $J_{s^2}$ and $J_t$ attain the Hodge ceiling $\rho=20$ (with ranks $2/1$ geometric/rational on $J_{s^2}$ and $1/1$ on $J_t$). Specialization at $s=2$ has torsion $(2,2)$ (verified via PARI), and even geometric torsion injects into the $I_0^*$ component group $(\ZZ/2\ZZ)^2$; hence torsion is $(2,2)$ on both surfaces. On $J_{s^2}$, a rational half $H$ of $P$ has height $1/2$, which is primitive because all heights lie in $\frac{1}{4}\ZZ$ (no positive height $\le 1/8$). Thus a rational section of $J_{s^2}$ is an integral multiple of a half of $P$ plus $2$-torsion, giving $2J_{s^2}(\QQ(s))=\ZZ P$. All $2$-torsion descends to $\QQ(t)$, whereas if an odd multiple of the half descended, so would the half, contradicting its slot obstruction~$t$; hence any admissible $c(t)$ over $\QQ(t)$ must be an odd multiple of $P$ (for $3P$, $z(3P)=8t(t^2-t-1)(t^2-t+1)(t^2+t-1)/((t^2-3t+1)(t^2+t+1))^2$ indeed makes $1+z(3P)\cdot\{1,t,1/t\}$ squares).

\emph{No free rational square parameter $s$.} At $s=1$ ($t=1$), the smooth locus of the cuspidal fiber $y^2=(z+1)^3$ has additive group coordinate $v=(z+1)/y$ (verified directly: the chord cubic has zero $v^2$-coefficient). Because $P=(0,1)$ is smooth at $s=1$, smooth reduction gives $z(nP)|_{s=1}=1/n^2-1<0$ for every integer $|n|>1$. Thus in the square model $c=m^2$, a usable argument $s^2$ cannot have $s$ as a free rational parameter (as $z(nP)$ cannot be a square $m(s)^2$ in $\QQ(s)$ for $|n|>1$, while $n=0,\pm 1$ give $z=\infty,0$; a constant $s$ with moving $m$ falls in row~5 of Table~\ref{tab:projections}, genus~$5$).

\emph{At most one degree-$1$ ratio in a triangle over $\QQ(t)$.} For a good rational $t$, full $2$-torsion leaves orders $3,4,6,8$ for $P$ by Mazur's theorem \cite{Mazur1977}. Computing $z_2=L^2/4-L$, $y_2=-1-Lz_2/2$, $z_3=((y_2-1)/z_2)^2-L-z_2$, and $z_4=((3z_2^2+2Lz_2+L)/(2y_2))^2-L-2z_2$, all ten numerators of $z_2$ and $z_i+\delta$ ($i\in\{2,3,4\}$, $\delta\in\{1,t,1/t\}$) have no nonzero rational root (ruling out torsion for $P$ at every good $t\in\QQ^\times\setminus\{\pm 1\}$; at $t=1$ use the cusp, and at $t=-1$, where the node splits over $\QQ(\sqrt{2})$, the nodal coordinate $v=y/(z-1)$ gives multiplicative parameter $(v-\sqrt{2})/(v+\sqrt{2})$ with modulus $\ne 1$ at $P$). At $t=0$, evaluating the regular rational expressions for adding $(z_2,y_2)$ to $(tu,y)$ gives $z'/t\to u+4y+4$ and $y'\to y+2$; starting at $(0,1)$, induction shows every odd multiple $(2k+1)P$ has leading coefficient $(2k+1)^2-1$ at $t=0$ (and symmetrically at $t=\infty$). For a second fractional-linear usable ratio $u$, the same argument gives $c=z(nP)(t)=z(mP)(u)$ ($|m|,|n|>1$). Its rational zeros are exactly $0,\infty$ in either parameter, hence $u=kt$ or $k/t$. Comparing the leading coefficients at both ends gives $n^2-1=k(m^2-1)=(m^2-1)/k$, whence $k^2=1$ and positivity of $m^2-1,n^2-1$ forces $k=1$, giving $u=t$ or $1/t$ (both forbidden in an oriented nontrivial triangle: $u=1/t$ makes the third ratio~$1$, and $u=t$ forces $1+c/t^2$ square despite a simple pole at $t=0$).
\end{proof}

\section{Moving heights, rank \texorpdfstring{$\ge 2$}{>= 2}, and all-height fiber exclusions}\label{sec:heights-fibers}

\subsection{Exact moving canonical height and cancellation inequality}\label{subsec:moving-height}

Let $C/\QQ$ be a smooth projective geometrically integral curve of genus~$g$ with nonconstant $c\in\QQ(C)$ of degree $d=\deg c\ge 1$ and $1+c=r^2$. For $P\in E_c(\CC(C))$ with normalized coordinate $t=X/c$, let $h(t)=\deg t$ (with $h(0)=h(\infty)=0$ for constant projective coordinates). In projective coordinates $(t,c)=([A:B],[a:b])$, duplication on $E_c$ is given by $t(2P)=[N:D]$, where
\[
  N = ab(A^2-B^2)^2, \qquad D = 4AB(bA+aB)(aA+bB),
\]
satisfying $N-D=c(t-1)^4-4(c+1)^2t^2$ and $N+D=c(t+1)^4+4(c-1)^2t^2$ on the affine chart. At any place $v$ of $C$:
\begin{itemize}
\item if $v(c)\ne 0$, put $k=|v(c)|$, $x=\min(k,|v(t)|)$ ($x=k$ for $O,D$), and $F_v(x)=\frac{(k-x)^2}{4k}$;
\item if $c(v)=\sigma\in\{\pm 1\}$, put $k=v(c-\sigma)$, $l=\min(k,\max(0,v(t+\sigma)))$ ($l=0$ for $O,D$), and $H_v(l)=l-\frac{l^2}{2k}$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:heights-fibers}(a)]
The sections $N,D$ have degree $4h(t)+2d$ before cancelling common zeros. The following order argument handles arbitrary contacts; selected formal arcs are also checked in \texttt{verify\_paper2.py}.
\begin{itemize}
\item Over $c=0,\infty$, invert $t$ or $c$ as needed so $v(c)=k>0$ and $v(t)\ge 0$. For $0<v(t)<k$, $(N,D)$ have orders $(k,2v(t))$; for $v(t)\ge k$, $(k,\ge 2k)$; for unit $t$, $D$ is a unit and $v(N)\ge k$. Hence $\delta=\min(k,2x)$ and $x'=|k-2x|$ (including cancellation at $t=\pm 1$).
\item Over $c=\sigma\in\{\pm 1\}$, for interior contact $0<l<k$, $N+\sigma D$ has order $\min(4l,2k)$ before cancellation (with possible increase at $2l=k$, where the clipped order is already $k$), and both $N,D$ have order $2l$. At full contact $l=k$, $N+\sigma D$ has order $2k$ while both $N,D$ have order $\ge 2k$; with no contact ($l=0$), $N+\sigma D$ is a unit. Thus $\delta=2l$ and $l'=2\min(l,k-l)$. Away from $c\in\{0,\infty,\pm 1\}$, $N$ and $D$ share no zero, and for $O,D$ one has $x=k,l=0$.
\end{itemize}
Direct algebra confirms $4F_v(x)-F_v(x')=k-\delta$ and $4H_v(l)-H_v(l')=\delta$. Summing over all places (with $\sum_{c=0,\infty}k=2d$) shows that
\begin{equation}\label{eq:exact-height}
  \lambda(P) := h(t) + \sum_{c=0,\infty} F_v(x_v) - \sum_{c=\pm 1} H_v(l_v)
\end{equation}
satisfies $\lambda(2P)=4\lambda(P)$ identically, and since the correction sums are uniformly bounded on $C$, $\lambda(P)=\lim_{k\to\infty}4^{-k}h(t(2^kP))$ is the exact canonical height on $E_c$ (the naive heights of $X$ and $t=X/c$ differ by at most $d$, giving the same limit). Moreover, for usable $t=t(P)$ ($P\in A_c$), the square tests $1+ct,1+c/t\in\square$ force $v(t)\equiv k\pmod{2}$ at poles of $c$ and whenever $|v(t)|>k$ over $c=0$ (and even $v(t)$ over units); at a contact $l>0$ over $c=\sigma$, $t+c$ and $t+1/c$ have positive even orders while their difference has order $k$, forcing $l=0$ whenever $k=1$ and even $l$ whenever $0<l<k$.

Now let $P,Q,R\in A_c$ form a nontrivial multiplicative triangle $t(P)t(Q)t(R)=1$ (all $t_i\ne 1$, so no two arguments are reciprocal, and $P\pm Q\ne D$). Let $z=t(P\pm Q)$. If $P\pm Q=O$, then $t=u$ and the naive cancellation loss is zero. Otherwise $z$ is finite and nonzero as a function (including nonzero constants), so $h(z)$ equals the sum of zero orders $\max(0,v(z))$. At any place where $v(t),v(u)$ have opposite signs with magnitudes $0<a\le b$, simultaneous inversion (adding $D$ to both $P,Q$, preserving $P\pm Q$) reduces to $(a,-b)$: in the midpoint and product formulas of Section~\ref{subsec:decoupling}, the sum of the two roots $t(P\pm Q)$ has valuation $\ge\min(a,a+b-k)$ ($k=|v(c)|$, $0$ at units) and their product has valuation $\ge 2a$, so \emph{both} outputs satisfy $v(z)\ge\min(a,a+b-k)$. Only opposite-sign places contribute to the naive cancellation loss $h(t)+h(u)-h(tu)$, namely $a$ (and $0$ otherwise). Checking the local residual $a+F_P+F_Q-F_R-F_z-\max(0,v(z))$ over $c=0,\infty$: at $b\ge k$, the loss $a$ is paid and at most one $F\le k/4$ survives; for like signs or zero order with $a,b<k$, the residual is at most $k/4-ab/(2k)$ when $a+b\le k$ (and $F(b)\le F(k-a)$ otherwise); for opposite signs with $a\le b<k$, the combined payment $F(\min(|q|,k))+\max(q,0)$ at $q=v(z)$ is nondecreasing and equals $(a+b)^2/(4k)$ at $q=a+b-k$, leaving worst residual $a+F(a)+F(b)-F(b-a)-(a+b)^2/(4k) = \allowbreak (k^2-a^2-b^2)/(4k)\le k/4$. Over $c=\sigma=\pm 1$, centering the nodal roots $-c,-1/c$ and dividing the ordinate by a local square root reduces the fiber to $UV=\mathrm{unit}\cdot\pi^{2k}$ (component group $I_{2k}$ cyclic, shorter distance $l$ satisfying the triangle inequality for either output $P\pm Q$); concavity of $H_v$ gives $H_z-H_P-H_Q\le 0$ ($H(a)+H(b)-H(a+b)=ab/k$ for $a+b\le k$, else $H(b)\ge H(k-a)$), leaving at most $H_R\le k/2$ (and $0$ at every simple place over $c=1$, where $l=0$). Summing over all places yields $\frac{1}{2}d$ from $\{0,\infty\}$, $\frac{1}{2}d$ from $c=-1$, and $\frac{1}{2}e$ from ramified places over $c=1$ (total $d+\frac{1}{2}e$), proving
\[
  \lambda(P)+\lambda(Q)-\lambda(R)-\lambda(P\pm Q) \;\le\; d+\tfrac{1}{2}e,
\]
which by the parallelogram law $\lambda(P+Q)+\lambda(P-Q)=2\lambda(P)+2\lambda(Q)$ and $2\langle P,Q\rangle=\lambda(P+Q)-\lambda(P)-\lambda(Q)$ gives~\eqref{eq:cancel-intro} (with both sign choices bounding both signs of $\langle P,Q\rangle$).

For constant $c=a/b\in\QQ^\times\setminus\{\pm 1\}$ ($\gcd(a,b)=1$), $d=e=0$ gives $2|\langle P,Q\rangle|\le\lambda(R)$. On a curve of genus~$1$, any nonconstant $\QQ$-morphisms to $E_c$ have commensurable linear parts (Lemma~\ref{lem:basic-tools}(a)), giving $\lambda(P_i)=n_i^2L$ ($L>0$). Ordering $n_1\ge n_2\ge n_3\ge 0$ (with $n_2>0$ for a nonconstant product-$1$ triple),~\eqref{eq:cancel-intro} yields $2n_1n_2\le n_3^2$, impossible. Moreover, $j(E_c)=256(a^4-a^2b^2+b^4)^3/(a^4b^4(a^2-b^2)^2)$ is nonintegral for every rational $c\ne 0,\pm 1$ (any odd prime dividing $ab(a^2-b^2)$ misses the numerator, while if $|a|,|b|$ are $1,2^n$ with $n\ge 1$ then $4^n-1>1$ has an odd prime factor), so $E_c$ has no complex multiplication and $\End_{\Qbar}(E_c)=\ZZ$ (since every CM elliptic curve has integral $j$-invariant \cite{Silverman2009}), extending the nonexistence of genus-$\le 1$ families to $\Qbar$.
\end{proof}

\subsection{Rank-\texorpdfstring{$\ge 2$}{>= 2} moving-family obstruction and the addition shortcut}\label{subsec:rank-two}

Let $C/\QQ$ be smooth, projective, and geometrically integral of genus $g\le 1$ with nonconstant $c\in\QQ(C)$ of degree~$d$ and $1+c=r^2$. Define the ramification penalty
\[
  J = \frac{1}{8}\Bigg(\sum_{c=0,\;k\ge 2}k + \sum_{c=\infty,\;k\ge 4}k\Bigg) + \frac{1}{4}\sum_{c=-1,\;k\ge 4}k,
\]
and let $e=\sum_{c=1,\;k\ge 2}k$ be the sum of full ramification indices at ramified places over $c=1$.

\begin{proof}[Proof of Theorem~\ref{thm:heights-fibers}(b)]
For $P\in A_c\setminus\langle T\rangle$, let $t=t(P)$ and $u=t(P+T)$. If $5J+6e<3d$ (in particular when $e=0$, since $J\le d/2$), then $e<d$, so $c$ has at least one simple place over $c=1$, which rules out the remaining boundary $2$-torsion points (whose slot is $[1-c^2]$) and ensures $t,u\ne 1$. From $(u-1)^2/u=4Kt/(t-1)^2$, valuation matching shows $x_u=k-x_t$ over $c=0,\infty$ and complementary contact $l_u=k-l_t$ over $c=-1$. Since $\sum_{0,\infty}(|v(t)|+|v(u)|)\ge 2d$, we have $h(t)+h(u)\ge d$, while $F(x)+F(k-x)=k/4-x(k-x)/(2k)$ and $H(l)+H(k-l)=k/2+l(k-l)/k$. Because $\lambda(P)=\lambda(P+T)$, averaging~\eqref{eq:exact-height} for $P$ and $P+T$ yields
\begin{equation}\label{eq:lambda-lower}
\begin{aligned}
  \lambda(P) = {}&\tfrac{1}{2}\big(h(t)+h(u)\big)
   + \tfrac{1}{2}\sum_{c=0,\infty}\Big(\tfrac{k}{4}-\frac{x(k-x)}{2k}\Big)\\
   &- \tfrac{1}{2}\sum_{c=-1}\Big(\tfrac{k}{2}+\frac{l(k-l)}{k}\Big)
   - \tfrac{1}{2}\sum_{c=1}\big(H_v(l_t)+H_v(l_u)\big).
\end{aligned}
\end{equation}
The negative terms $x(k-x)/(2k)\le k/8$ and $l(k-l)/k\le k/4$ vanish by integrality and parity whenever $k=1$ over $0$, $k\le 2$ over $\infty$ (since $k$ is even over $\infty$ by $r^2=1+c$ and $x\equiv k\pmod{2}$), or $k\le 2$ over $-1$ (since interior $l$ is even). Over $c=1$, $H_v(l_t)=H_v(l_u)=0$ at every simple place ($k=1$) and each term is at most $k/2$ at ramified places, contributing at most $\frac{1}{2}e$ to the subtraction; thus $\lambda(P)\ge (d-J-e)/2$. When $e=0$, this gives $\lambda(P)\ge d/4$ (ruling out extra torsion in $A_c$), with equality requiring $k\ge 2,4,4$ over $0,\infty,-1$, which costs ramification $\ge (\frac{1}{2}+\frac{3}{4}+\frac{3}{4})d=2d$ and leaves zero outside ramification in genus $g\le 1$. Meanwhile, following \cite{SchuttShioda2010}, the minimal model $E_c$ has fibers $I_4,I_4,I_2,I_2$ over $0,\infty,1,-1$, so pullback to $C$ has $\chi=d$ and trivial rank $2+12d-b$ ($b$ distinct places over $\{0,\infty,\pm 1\}$), yielding $\rank E_c(\CC(C))\le 10d+2g-2-(12d-b)=2g-2-2d+b=R_{\mathrm{out}}$ (the outside ramification over $\{0,\infty,\pm 1\}$; e.g., on the $c$-, $r$-, and $v$-lines, where $c=(2v/(1-v^2))^2$, the pullbacks have fibers $I_4^2I_2^2$, $I_8I_4^3I_2^2$, and $I_8^4I_4^2I_2^4$ with trivial ranks $10,20,40$, hence geometric rank~$0$). Thus $\lambda(P)>d/4$ strictly whenever $e=0$ and $\rank\ge 1$; in the ramified regime $5J+6e<3d$, we obtain $\lambda(P)\ge(d-J-e)/2>(d+e/2)/5$.

Rank~$0$ is impossible since $\langle T\rangle$ supplies no admissible nontrivial argument. Suppose for contradiction that the subgroup generated by $P,Q,R$ and $T$ has free rank~$1$, and take a generator $G$ of its free quotient with $L=\lambda(G)>d/4$ (resp.\ $>(d+e/2)/5$). Write the three free multipliers (ordered and signed) as $n_1\ge n_2\ge n_3\ge 1$ ($n_3\ge 1$ since the sole usable torsion argument is $t=1$). Applying~\eqref{eq:cancel-intro} gives $(2n_1n_2-n_3^2)L\le d+\frac{1}{2}e$. Since $2n_1n_2-n_3^2\ge 2n_1-1$, for $L>d/4$ only $(n_1,n_2,n_3)\in\{(1,1,1),(2,1,1)\}$ survive (and for $L>(d+e/2)/5$, also $(2,2,2)$, which reduces to $(1,1,1)$ upon replacing $G$ by $2G$).

Set $t=t(G)$ and $u=t(G+T)$ (neither $\pm 1$, nor $u=t^{\pm 1}$), so $K=(1+c)^2/c=(t-1)^2(u-1)^2/(4tu)$. The index-$1$ arguments are $t,u$ and their inverses; an equality $t=u^{\pm 1}$ would force torsion or $T\in\{O,D\}$, and using only one argument up to inversion would require a rational cube root of unity or the argument~$1$. For the doubled index, duplication gives $V=u(t+1)^2/(t(u+1)^2)$ and the product law with difference $T$ gives $W=((tu-1)/(t-u))^2$, up to inversion. Inverting one input fixes $V$ and inverts $W$, while swapping inputs inverts $V$ and fixes $W$. For a repeated factor, invert that input to reverse its square with $V$ fixed, or invert the unused input to reverse $W$; for mixed factors, orient them to target $tu$, then invert both to reverse the target with both outputs fixed. Thus the unique $(1,1,1)$ case is $u=t^2$, and the $(2,1,1)$ cases reduce to $V=t^2$, $W=t^2$, $V=tu$, and $W=tu$:
\begin{enumerate}
\item $u=t^2$: $K(K-4)$ has squarefree sextic odd support $(t-1)^4(t+1)^2-16t^3$, giving genus~$2$.
\item $V=t^2$: $K=-(t-1)^3(4t^2+3t+1)/(4t^4)$, so $K(K-4)$ has squarefree sextic odd support $(t-1)(4t^2+3t+1)(4t^3-t^2+2t-1)$, giving genus~$2$.
\item $W=t^2$: $(1-t^2)(t^2-2tu+1)=0$ yields $K=(t-1)^6/(8t^2(t^2+1))$, whose discriminant $K(K-4)$ has four simple roots $t^4-8t^3-2t^2-8t+1$ (genus~$1$), disjoint from $t^2+1=0$; over $t=\pm\iu$, the two geometric sheets have $c$-orders $+1,-1$, so $r^2=1+c$ branches at least twice over genus~$1$, giving genus $\ge 2$.
\item $V=tu$: discarding the boundary factor $tu-1$ leaves $u=-(2t+1)/t$, which makes $K(K-4)$ a square times $9t^2+2t+1$; parametrizing $\sqrt{9t^2+2t+1}=1+ht$ gives $t=2(1-h)/(h^2-9)$ and $c=-16(h-3)(h+1)/((h-5)(h-1)^2(h+3))$ (or its inverse), for both of which $1+c$ has four simple numerator roots and two odd poles, giving genus~$2$.
\item $W=tu$: setting $z=(tu-1)/(t-u)$ and $b=z(t+u)$ gives the smooth genus-$1$ curve $b^2=5z^4-2z^2+1$ with $K=(z^2+1-b/z)^2/(4z^2)$; the norm of $z(z^2+1-4z)-b$ is $(z-1)^2(z^4-6z^3-2z-1)$, whose four simple quartic roots avoid $0,\pm 1$ and the branch locus, giving four simple zeros of $K-4$ and genus $\ge 3$.
\end{enumerate}
Constant parameters in any of these five reductions would force constant $K$ and hence constant $c$; thus each yields a nonconstant morphism from $C$ onto a necessary cover of genus $2,2,\ge 2,2,\ge 3$, respectively, impossible for $g(C)\le 1$. Therefore the three points of each triangle span rank at least~$2$ in $E_c(\QQ(C))$, forcing $R_{\mathrm{out}}\ge 2$.

\emph{Addition-shortcut obstruction.} For $c=m^2$, multiplying $1+m^2x^2$ and $1+x^2/m^2$ yields the auxiliary Jacobi quartic $Y^2=1+(m^2+m^{-2})x^2+x^4$ (case $k=-1$ of Section~\ref{subsec:jacobi-law}). Its addition outputs for two inputs $x,y_0$ ($x^2,y_0^2\ne 0,1$, $x^2\ne y_0^{\pm 2}$) have abscissa product $(t-u)/(1-tu)$ ($t=x^2,u=y_0^2$). Requiring both outputs to yield $xy_0$ and $x/y_0$ (up to sign) forces $t-u=\pm t(1-tu)$. One sign gives $u(t^2-1)=0$ and is excluded; the other gives $1+x^4=2(x/y_0)^2$, whence $(2x^2,4x^2/y_0)$ lies on $Y^2=X^3+4X$, which has algebraic rank~$0$ and sole nonzero finite torsion abscissa $X=2$ ($x^4=1$). For a single sum coincidence, choose signs to give $xy_0$; this solves for $b=(tu(1-tu)+t-u)/(2ty_0)$ and $L_0=m^2+m^{-2}=(b^2-1-u^2)/u$, yielding two octics $4t^2u^2(L_0\pm 2)$ whose square roots recover $m\pm 1/m$. The two octics have no common root since they differ by $16t^2u^2$ and each takes value $t^2$ at $y_0=0$; their discriminants in $y_0$ vanish at rational $x$ only for $x\in\{0,\pm 1\}$. Thus for any fixed rational $x\ne 0,\pm 1$, the rank-$2$ necessary cover has $16$ branch values and genus $1+2^0\cdot(16-4)=13$. Above each of the eight roots for $L_0+2$ there are two points with $m$ a unit and $1+m^2=m(m+1/m)$ of order~$1$ (its poles are even and there are no other zeros), giving $16$ branch points and genus $1+2^{-1}(4\cdot 13-4+16)=33$ upon adjoining $r=\sqrt{1+m^2}$.
\end{proof}

\subsection{Arithmetic height bounds, rank-\texorpdfstring{$2$}{2} fibers, and all-height exclusions}\label{subsec:fibers}

Now work over $\QQ$ for a fixed rational $c=a/b\ne 0,\pm 1$ ($\gcd(a,b)=1$, $b>0$) with $1+c=r^2$. Define $H(A/B)=\max(|A|,|B|)$ in lowest terms, $H(\infty)=1$, $h=\log H$, and $\lambda(P)=\lim_{j\to\infty}4^{-j}h(t(2^jP))$. On the integral model $E_{a,b}:Y^2=X(X+b^2)(X+a^2)$ ($t=X/(ab)$), define the height constants
\begin{align*}
  U &= 4(|a|+b)^2, & V_+ &= 16(a^2-b^2)^2,\\
  V &= 16(|a|+b)^2\max\big(|a|b,(|a|-b)^2\big), & W &= 32(|a|+b)^2.
\end{align*}

\begin{proof}[Proof of Theorem~\ref{thm:heights-fibers}(c)]
\emph{Explicit arithmetic height bounds and finiteness.} For primitive integer coordinates $t=A/B$, in the duplication bounds transfer $c<0$ via $a\mapsto |a|$, $t\mapsto -t$ (so assume $a>0$ for the gcd and real estimates). For $p\mid ab$, a nonunit input makes $A^2-B^2$ a unit, while unit inputs make both linear forms units, so $v_p(\gcd(N,D))\le v_p(4ab)$. For $p\nmid ab$, a nonunit input makes $N$ a unit; otherwise set $h_p=v_p(a^2-b^2)$. At odd $p$, use $N$ if $v_p(A^2-B^2)\le h_p$, while above that threshold one $A-\epsilon B$ has order $>h_p$, giving both linear forms order $v_p(a+\epsilon b)\le h_p$; at $p=2$, the smaller difference order is~$1$, so use $N$ through $h_2+1$ and the same expansion above. Hence $\gcd(N,D)\mid 4|a|b(a^2-b^2)^2$ (including zero forms). Normalizing $\max(|A|,|B|)=1$ and setting $x=\min(|A|,|B|)$: if $x\le 1/2$ then $|N|\ge 9|a|b/16$; if $x>1/2$ with like signs then $|D|\ge |a|b/4$; if $x>1/2$ with unlike signs then $|D|=4x||a|b(1-x)^2-(|a|-b)^2x|$, so unless $|N|\ge(|a|-b)^2/4$ we get $|D|\ge(|a|-b)^2/2$. Meanwhile $\max(|N|,|D|)\le 4(|a|+b)^2=U$. Dividing by the gcd bound gives $h(t(2P))-4h(t(P))\in[-\log V,\log U]$ (and $\ge-\log V_+$ when $a>0,t\ge 0$, which telescopes because doubling preserves $t\ge 0$). Summing the geometric series gives
\begin{equation}\label{eq:arith-height}
  3h(t) - \log V \;\le\; 3\lambda(P) \;\le\; 3h(t) + \log U
\end{equation}
(with $V_+$ in place of $V$ when $a>0$ and $t\ge 0$). For a nonreciprocal triangle $t(P)t(Q)t(R)=1$ (all $t_i\ne 1$, so $P\pm Q\ne D$; if $P\pm Q=O$ then $t=u$ and naive loss is zero), at each finite prime the root bound leaves loss at most $v_p(|ab|)\log p$ beyond counting zeros of $z=t(P\pm Q)$, while at the real place setting $T=|t|>1>|u|$ and $M=\min(T,1/|u|)$ gives for $M\ge 2$: $|t-u|\ge 3T/4$, $|t+u|\le 5T/4$, $|tu\pm 1|\le 2T/M$, so the root sum is bounded by $16(5+4|c+1/c|)/(9M)$ and the smaller root by $8/(3M)$, yielding $|z|\le 32(2+|c+1/c|)/M$ for both roots (and direct payment for $M<2$). By the product formula, $h(t)+h(u)-h(tu)-h(z)\le\log W$. Applying~\eqref{eq:arith-height} twice in each direction gives
\begin{equation}\label{eq:arith-cancel}
  2|\langle P,Q\rangle| \;\le\; \lambda(R) + \tfrac{1}{3}\log(U^2V^2W^3).
\end{equation}
Rank~$0$ is immediate by finiteness of torsion. In rank~$1$ (free generator of height $L>0$), writing multipliers $n_1\ge n_2\ge n_3\ge 0$ for a triangle, if $n_2>0$ then $(2n_1-1)L\le \frac{1}{3}\log(U^2V^2W^3)$ bounds $n_1$; if $n_2=0$ then $3n_1^2L\le\log(UV^2)$ by~\eqref{eq:arith-height}. Since every label belongs to a triangle and torsion is finite, only finitely many lifts remain; for each, the genus-$49$ cover (Table~\ref{tab:projections}) and Faltings' theorem \cite{Faltings1983} give finitely many sevenths.

\emph{Algebraic rank-$2$ fibers.} Exact PARI \texttt{ellrank} descent (effort~$0$, matching lower and upper bounds) plus explicit Kummer-independent infinite-order witnesses certify $\rank E_c(\QQ)=2$ and torsion $(4,2)$ on $c\in\{91/9,133/36,240/49\}$, with second-slot dimensions $3,3,2$, respectively (the exact witness points and signed squarefree slot vectors are verified in \texttt{verify\_paper2.py}). For every multiplicative triangle $t_1t_2t_3=1$ on these fibers, $[X_1X_2X_3]=[c^3]=[c]\ne 1$, so no signed group sum of the three points can vanish.

\emph{Saturation and all-height exclusion on the four rank-$1$ Pythagorean fibers.} On $c\in\{64/225,\allowbreak 225/64,\allowbreak 400/441,\allowbreak 1600/81\}$, exact PARI descent certifies $\rank E_c(\QQ)=1$ and torsion $(8,2)$, with explicit integral-model free witnesses $G=(-25992,3744216)$ (for $64/225$ and $225/64$), $G=(-84707280/529,\allowbreak 10176974640/12167)$ (for $400/441$), and $G=(3504640/81,\allowbreak 54613941760/729)$ (for $1600/81$), and second-slot rank~$2$ on torsion (so the torsion kernel of the second slot is $\langle T\rangle$). On $64/225$ and $225/64$, the second slot of $G$ lies outside the span of the torsion slots (total dimension~$3$), forcing every point of $A_c$ to have even free index (step $s=2$); on $400/441$ and $1600/81$, $G$ itself lies in $A_c$ (step $s=1$).

Let $F$ be a true free generator of $E_c(\QQ)/\mathrm{tors}$, so $G\equiv mF\pmod{\mathrm{tors}}$ with $m>0$ odd (by Kummer independence mod~$2$). For each good prime $p$ in the order-$16$ list of Table~\ref{tab:rank1-fibers} (checked by matching PARI counts to independent quadratic character sums), $\#E_c(\FF_p)=16$, so the full torsion $(8,2)$ exhausts the reduction and $8F\equiv O\pmod{p}$, giving $v_p(t(8F))\le -2$. With $P_0$ the product of these primes, $t(8F)>0$ and~\eqref{eq:arith-height} yield $3\lambda(F)\ge\frac{1}{64}\log(P_0^6/V_+)>0$. Putting $H=H(t(16G))$ (the naive height of the positive rational $t(16G)$), equation~\eqref{eq:arith-height} gives
\begin{equation}\label{eq:16G-bounds}
  \frac{\log(H^3/V)}{256} \;\le\; 3\lambda(G) \;\le\; \frac{\log(H^3U)}{256} \;\le\; \frac{\log(H^3V)}{256}.
\end{equation}
On all four fibers, exact integer comparison verifies $H^3VV_+^{100}<P_0^{600}$, forcing $m^2=\lambda(G)/\lambda(F)<25$ and hence $m\in\{1,3\}$. At the listed order-$48$ prime $q$, $\#E_c(\FF_q)=48$ and $16G\not\equiv O\pmod{q}$. If $3\mid m$, then $G$ is a triple since the torsion is $2$-primary; every triple in a group of order~$48$ is killed by~$16$, contradiction. Hence $m=1$, so $G$ is saturated.

Now write the three points of a nontrivial multiplicative triangle as $P_i=\pm n_isG+T_i$ with $T_i\in\langle T\rangle$ and $n_1\ge n_2\ge n_3>0$ (since torsion gives only $0,\infty,1$). If $n_2=1$, then $n_3=1$ and $h(t(P_1))\le h(t(P_2))+h(t(P_3))$; applying~\eqref{eq:arith-height} to these three points and using $\lambda(P_i)=n_i^2s^2\lambda(G)$ gives $3(n_1^2-2)s^2\lambda(G)\le\log(UV^2)$. For $n_2\ge 2$,~\eqref{eq:arith-cancel} and $2n_1n_2-n_3^2\ge 4n_1-4$ give $(4n_1-4)s^2\lambda(G)\le\frac{1}{3}\log(U^2V^2W^3)$. Using the exact lower bound $3\lambda(G)\ge\frac{1}{256}\log(H^3/V)$ from~\eqref{eq:16G-bounds}, excluding every index $n_1\ge n$ reduces to the exact integer inequality
\begin{equation}\label{eq:cutoff-ineq}
  H^{3Cs^2} \;>\; V^{Cs^2} B^{256}
\end{equation}
for $(C,B)=(n^2-2,\,UV^2)$ and $(4n-4,\,U^2V^2W^3)$. (Independently, $H_{32}=H(t(32G))$ even satisfies $H_{32}^3U^4>H^{12}V$ on all four fibers, certifying the stronger lower bound $\frac{1}{256}\log(H^3/U)$ as well.) Exact arbitrary-precision integer comparisons in \texttt{verify\_paper2.py} verify~\eqref{eq:cutoff-ineq} with positive binary-length margins exceeding $11{,}900$ bits on every fiber (Table~\ref{tab:rank1-fibers}), forcing $1\le n_1<n$.

Finally, modulo inversion the remaining candidate arguments are $t(isG)$ and $t(isG+T)$ for $1\le i<n$ (giving $4$ columns for $n=3$ and $6$ columns for $n=4$). Evaluating their $p$-adic valuations at the prime rows listed in Table~\ref{tab:rank1-fibers} yields square integer matrices of nonzero determinants $16,16,-128,64$, respectively. Any multiplicative triangle $t_1^{\pm 1}t_2^{\pm 1}t_3^{\pm 1}=1$ would supply a coefficient vector of odd coordinate sum in the kernel (necessarily nonzero even allowing repeated columns), contradicting invertibility of the valuation matrix. Thus no constant-product rational sextuple (and hence no $6+1$ septuple) exists on any of these four fibers at any height.
\end{proof}

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Certified saturation, all-height cutoff margins~\eqref{eq:cutoff-ineq}, and valuation determinants on the four rank-$1$ Pythagorean fibers.}
\label{tab:rank1-fibers}
\begin{tabular}{@{}lllrrlr@{}}
\toprule
$c=a/b$ & Order-$16$ primes & $q_{48}$ & $s$ & $n$ & Bit margins & Val.\ primes ($\det$) \\
\midrule
$64/225$ & $11,13,19$ & $37$ & $2$ & $3$ & $39451,\; 27224$ & $11,13,29,31$ ($16$) \\
$225/64$ & $11,13,19$ & $37$ & $2$ & $3$ & $39451,\; 27224$ & $11,13,29,31$ ($16$) \\
$400/441$ & $11,13,17,19,23$ & $43$ & $1$ & $4$ & $46614,\; 11933$ & $23,3,61,53,43,83$ ($-128$) \\
$1600/81$ & $11,13,17,19,23$ & $43$ & $1$ & $4$ & $56810,\; 18134$ & $37,13,47,89,43,151$ ($64$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Jacobi and Edwards lattices, AP Diagonal Theorem, and odd-place bounds}\label{sec:jacobi-edwards}

\subsection{Jacobi addition law, Picard trivialization, and sharp \texorpdfstring{$11$}{11}-test optimality}\label{subsec:jacobi-law}

Let $J:y^2=f(x)=1+Lx^2-kx^4$ ($k=c^2\in(\QQ^\times)^2$, $L\in\QQ$, origin $O=(0,1)$, automatic smoothness $L^2+4k\ne 0$), with normalized coordinate $a(P)=cx(P)^2$ and degree-$2$ Weierstrass quotient $\pi:J\to E:Y^2=X(X^2+LX-k)$ via $\xi=1/x^2$, $\eta=y/x^3$ (kernel $\{O,(0,-1)\}$; the two conjugate infinities of $J$ over $\QQ(\iu)$ are $2$-torsion points mapping to $T=(0,0)\in E[2]$). For $P=(x,y),Q=(u,w)\in J$, set $D(P,Q)=1+kx^2u^2=1+a(P)a(Q)$ and $N_\pm=xw\pm uy$. Taking the derivative along $y\partial_x+(Lx-2kx^3)\partial_y$ and reducing modulo $y^2=f(x),w^2=f(u)$ shows that the candidate $(N_+/D,\;((1-kx^2u^2)(yw+xuL)-2kxu(x^2+u^2))/D^2)$ lies on $J$, sends $O$ to $Q$, and has the same invariant differential as translation by $Q$, so their difference is constant and zero. Thus $x(P\pm Q)=N_\pm/D$, yielding the product and cocycle identities
\begin{equation}\label{eq:jacobi-cocycle}
  x(P+Q)x(P-Q) = \frac{x^2-u^2}{D(P,Q)}, \qquad
  D(P+Q,P-Q) = \frac{(1+kx^4)(1+ku^4)}{D(P,Q)^2}.
\end{equation}
On the classical split model $L=k-1$ ($f(x)=(1-x^2)(1+kx^2)$), the factor $1-x^2$ is independent of $f$ on the $x$-line and has even divisor on $J$, so adjoining $C,B$ with $C^2=1-x^2$, $B^2=1+kx^2$, and $CB=y$ gives a pointed $2$-isogeny on which compatible lifts satisfy $C_+C_-=h-v$ and $B_+B_-=h+kv$ (with signs fixed at $(O,O)$, where $h=(1-kx^2u^2)/D$ and $v=(x^2+u^2)/D$), recovering $D=2/(1+h)$ and $D/(D-1)=2/(1-h)$ (same rational square class since $D-1=(cxu)^2$). Nevertheless, translating both $P,Q$ by the same infinity point sends $x\mapsto\pm\iu/(cx)$, preserving both outputs $P\pm Q$ while sending $cxu\mapsto -1/(cxu)$ and swapping $D\leftrightarrow D/(D-1)$; if $D/G=r^2$ for a rational function $G$ of the outputs, this involution would send $r\mapsto\pm r/(cxu)$ whose square sends $r\mapsto -r$, impossible.

On $E\times E$, the function $F(U,V)=1+k/(\xi_U\xi_V)$ (pulling back to $D(P,Q)$ on $J\times J$) has Cartier divisor
\begin{equation}\label{eq:jacobi-div}
  \Div_{E\times E}(F) = (U+V=T) + (U-V=T) - 2(U=T) - 2(V=T).
\end{equation}
Define $D_n\in\QQ(E)^\times$ inductively by $D_0=D_1=1$, $D_{-n}=D_n$, and $D_{n+1}=F(nU,U)D_n^2/D_{n-1}$, so $\Div(D_n)=[n]^*[T]-n^2[T]$ and $D_n(O)=1$, giving $F(mU,nU)=D_{m+n}D_{m-n}/(D_m^2D_n^2)$.

\begin{lemma}[Normalized lattice identity on $E^r$ accounting for Picard $2$-torsion]\label{lem:picard-2tors}
For every $v=(v_1,\dots,v_r)\in\ZZ^r$, let $\phi_v:E^r\to E$ be $\phi_v(G_1,\dots,G_r)=\sum_{i=1}^r v_iG_i$, and let $B_v=\phi_v^*[T]$ (with $B_0=0$). There exists a unique family of rational functions $D_v\in\QQ(E^r)^\times$ with $D_v(O,\dots,O)=1$ such that $\Div(D_v)=B_v-\sum_i v_i^2p_i^*[T]-\sum_{i<j}v_iv_j\big(B_{e_i+e_j}-p_i^*[T]-p_j^*[T]\big)$ (where $p_i:E^r\to E$ is the $i$-th projection), and for all $v,w\in\ZZ^r$ (including $v=\pm w$ via the rational extension at~$O$),
\begin{equation}\label{eq:lattice-ratio}
  F(\phi_v,\phi_w) = \frac{D_{v+w}\,D_{v-w}}{D_v^2\,D_w^2}.
\end{equation}
\end{lemma}

\begin{proof}
Let $C_v=\sum_i v_i^2p_i^*[T]+\sum_{i<j}v_iv_j(B_{e_i+e_j}-p_i^*[T]-p_j^*[T])$ and set $R(v)=[B_v-C_v]\in\Pic(E^r_{\Qbar})$. By~\eqref{eq:jacobi-div} and the theorem of the cube, both $B_v$ and $C_v$ satisfy the parallelogram law $X(v+w)+X(v-w)\sim 2X(v)+2X(w)$ in $\Pic(E^r_{\Qbar})$, and $R(v)=0$ at $v=0$, every basis vector $e_i$, and every pairwise sum $e_i+e_j$. Taking consecutive first differences shows $R(v)$ is multi-affine in $v\in\ZZ^r$ with values in the abelian group $\Pic(E^r_{\Qbar})$; applying the parallelogram law in direction $e_i+e_j$ annihilates \emph{twice} every mixed coefficient of degree $\ge 2$, and constant and linear terms vanish. (Note that one cannot simply cancel $2$ in an abelian group: e.g.\ $v_1v_2v_3\bmod 2$ on $\ZZ^3$ obeys the parallelogram law and vanishes on all vectors of support $\le 2$.) Thus $2R(v)=0$ for all $v\in\ZZ^r$.

Furthermore, the restriction of $B_v-C_v$ to every coordinate axis $E_i\hookrightarrow E^r$ equals $[v_i]^*[T]-v_i^2[T]=\Div(D_{v_i})$, which is principal. Over $\CC$, a $2$-torsion line bundle $\mathcal{L}\in\Pic(E^r_\CC)[2]$ corresponds to an unramified double cover (local square roots of a trivialization of $\mathcal{L}^{\otimes 2}$) classified by a homomorphism $\pi_1(E^r_\CC)\to\{\pm 1\}$. Because $\mathcal{L}$ restricts trivially to every coordinate axis $E_i$, this character vanishes on every factor of $\pi_1(E^r_\CC)=\prod_{i=1}^r\pi_1(E_i)$ and is therefore trivial, forcing $\mathcal{L}\cong\mathcal{O}_{E^r_\CC}$. By invariance of $H^0$ under extensions of algebraically closed fields and properness, $B_v-C_v$ is principal over $\Qbar$; normalizing its defining function $D_v$ to $1$ at $(O,\dots,O)$ (disjoint from all supports) gives uniqueness and Galois descent to $\QQ(E^r)^\times$. Since $C_{v+w}+C_{v-w}=2C_v+2C_w$ as divisors, the quotient $D_{v+w}D_{v-w}/(D_v^2D_w^2)$ has divisor $B_{v+w}+B_{v-w}-2B_v-2B_w=\Div(F(\phi_v,\phi_w))$, and both sides take value~$1$ at the origin, proving~\eqref{eq:lattice-ratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jacobi}(a)]
Take $G_1,\dots,G_r$ to be the generic projections on $J^r$ and $P_i=v_i\cdot\mathbf{G}$. Each pair $(i,j)$ ($1\le i<j\le 7$) contributes an edge joining the two nonzero classes $[v_i+v_j],[v_i-v_j]\in(\ZZ^r\setminus\{0\})/\{\pm 1\}$; by~\eqref{eq:lattice-ratio}, every cycle in this graph produces a rational square (as each vertex appears an even number of times and all $D_{v_i}^2$ are squares), giving rank $\le V-C$. Conversely, pick any primitive direction $w\in\ZZ^r$ and largest multiplier $n$ occurring among vertices $nw$; on the component of $E^r$ where the primitive coordinate has order $2n$ with $n$-multiple $T$, no smaller positive multiple hits $T$, while all other directions stay nonconstant. Stripping maximal multipliers inductively proves $\FF_2$-independence of the divisors modulo~$2$ (preserved under the surjective \'etale pullback $J^r\to E^r$), proving exact rank $V-C$. For a translated progression $P_i=P+iQ$, writing $s_i=D_{(1,i)}(\pi P,\pi Q)$ and $C'_j=D_{(2,j)}(\pi P,\pi Q)$ in~\eqref{eq:lattice-ratio} gives
\[
  F(P_i,P_j) = \frac{C'_{i+j}\,D_{j-i}(\pi Q)}{s_i^2\,s_j^2} \qquad (i<j).
\]
In particular, all evaluations at rational points are regular and nonzero (since no rational point of $J$ maps to $T$), and the same-sum comparisons for gaps $1,\dots,6$ impose $D_3,D_5,D_4/D_2,D_6/D_2\in(\QQ^\times)^2$ (with edges $(0,3),(1,2)$ giving $D_3\in(\QQ^\times)^2$).

For the sharp minimum~$11$, orient $v_1<\dots<v_7$ positively in a lexicographic basis of their free span; then $0<|v_j-v_i|<v_i+v_j$, so choosing one pair per distinct sum gives independence by the largest sum. The border runs $(v_1+v_2<\dots<v_1+v_7<v_2+v_7<\dots<v_6+v_7)$ give at least $11$ distinct sums. Achieving rank~$11$ forces every monotone path of $10$ unit steps from $(1,2)$ to $(6,7)$ to list the same $11$ sums; comparing the two routes around each square $(i,j)$ ($j-i\ge 2,j\le 6$) equates the six gaps $g_k=v_{k+1}-v_k$ along a connected graph, forcing an arithmetic progression $v_i=A+(i-1)B$. A sum $2A+sB$ meets a difference $dB$ only when $2A=\ell B$ with $\ell=d-s\in\{1,\dots,5\}$, yielding $6-\ell$ identifications and ranks $(11,11,13,13,15,15)$ for $\ell=1,2,3,4,5$ and no overlap; thus rank~$11$ is attained precisely, up to reordering and individual negations, at $\ell=1$ ($B=2A$, giving $(v,3v,\dots,13v)$) and $\ell=2$ ($A=B$, giving $(v,2v,\dots,7v)$) for any nonzero $v\in\ZZ^r$. Direct counts give $(V,C,\rank)=(17,2,15)$ for translated APs, $(20,4,16)$ for the $2\times 3+1$ grid $\{(1,0),(2,0),(3,0),(0,1),(1,1),(2,1),(3,1)\}$, and $(42,21,21)$ for seven independent generators.

For rational torsion shifts, the image $K\le E(\QQ)_{\mathrm{tors}}$ is cyclic and $T\notin K$ (since the lifts of $T$ are nonrational infinities). Choosing prime-by-prime geometric torsion coordinates with $K$ in the first factor puts the second coordinate of $T$ at $1/2$ (at the prime~$2$), so preimages of $T-\tau$ under $[n]$ with second coordinate $1/(2n)$ still isolate maximal multipliers and disjoint shifts, preserving the free lower bound whenever free projections are distinct nonzero up to sign.

For opposite signs on the classical model ($L=k-1$, $k=c^2\ne 1$), $\xi\mapsto k/\xi$ changes the double-cover branch set from $\{0,\infty,1,-k\}$ to $\{0,\infty,k,-1\}$, making the mixed zero divisor of $1-a(P_i)a(P_j)$ reduced and irreducible on $E\times E$. The kernel of the AP isogeny $(P,Q)\mapsto(P+iQ,P+jQ)$ ($\det=j-i\ne 0$) acts transitively by translations on the pullback components, so they share the same numerical class; testing on generic translates of an elliptic direction $(m,n)$ gives degree form $2((m+in)^2+(m+jn)^2)$ with determinant proportional to $(i-j)^2$, whose coefficients determine $i+j$ and $i^2+j^2$ (hence $\{i,j\}$ uniquely). Thus even split components cannot be shared between distinct mixed edges or with a rank-$1$ fiber, so every opposite-sign edge adds an independent class, giving alternating AP rank $12+7=19$ (and similarly $9+8=17$ on $y^2=(1-x^2)(1-c^2x^2)$ with $c^2\ne 1$, where $\xi\mapsto -c^2/\xi$ reverses signs). Finally, on $y^2=1+Lx^2-c^2x^4$ the two infinities are conjugate over $\QQ(\iu)$, so $J(\QQ)_{\mathrm{tors}}$ is cyclic of even order $\le 12$ \cite{Mazur1977} and its image in $x^2$ has size $\le 6$ (while sign-flipping a repeated magnitude against a third entry forces $1\pm t^2$ both nonzero squares, giving $(-t^2,tw)$ on the rank-$0$ curve $Y^2=X^3-X$); on $y^2=(1-x^2)(1-c^2x^2)$ ($c^2\ne 1$) both infinities are rational torsion, Mazur bounds the quotient torsion by~$8$, and pairing by reciprocal translation by~$T$ excludes both members (edge $0$ or $2$), giving cap~$4$.
\end{proof}

\subsection{The AP Diagonal Theorem, exact genera, and Somos obstructions}\label{subsec:ap-diag}

\begin{proof}[Proof of Theorem~\ref{thm:jacobi}(b)]
Let $P_i=P+iQ$ ($0\le i\le 6$) be a same-sign rational Diophantine septuple on $J:y^2=1+Lx^2-c^2x^4$. By the torsion cap~$6$ above, $Q$ has infinite order, so every $nQ$ ($n\ne 0$) has finite nonzero $x$ and $y\ne 0$ (since $y=0$ doubles to $x=0$, and neither infinity is rational). Write $q=a(Q)$, $b=a(2Q)$, $e=a(3Q)$, $A_i=a(P_i)$, and $C(t)=1+t^2$.
\begin{enumerate}
\item Applying~\eqref{eq:jacobi-cocycle} to the five gap-$2$ edges $(P_i,P_{i+2})$, the centered gap-$4$ edge $(P_1,P_5)$, and the gap-$6$ edge $(P_0,P_6)$ forces $C(A_1),\dots,C(A_5),C(q),C(b),C(e)$ to share a single rational square class $\kappa\in\QQ^\times/(\QQ^\times)^2$. Comparing the gap-$3$ edge $(P_0,P_3)$ and gap-$1$ edge $(P_1,P_2)$ (same sum) gives $D_3=(1+qb)D_2^2\in(\QQ^\times)^2$, forcing $1+qb\in(\QQ^\times)^2$.
\item Suppose a prime $p$ has odd valuation in $\kappa$. Since $v_p(1+t^2)=0$ if $v_p(t)>0$ and $2v_p(t)$ if $v_p(t)<0$, all eight quantities $A_1,\dots,A_5,q,b,e$ must be $p$-adic units. In particular $v_p(c)=-2v_p(x(Q))$ is even. At $p=2$, the unit $qb=(cx(Q)x(2Q))^2\equiv 1\pmod{8}$ makes $1+qb\equiv 2\pmod{8}$, contradicting $1+qb\in(\QQ^\times)^2$. Thus $p$ is odd; set $\rho=\overline{q}\in\FF_p$, so $\rho^2=-1$ and all eight residues lie in $\{\pm\rho\}$.
\item For two of these eight units $r,s$ with equal residue $\pm\rho$ and $1+rs\in(\QQ_p^\times)^2$, let $d=v_p(s-r)$ and $h=v_p(C(r))>0$ (odd). If $d>h$ then $1+rs=C(r)+r(s-r)$ has odd valuation $h$; if $d<h$ then $v_p(1+rs)=d$ is even and $C(s)=C(r)+(s-r)(s+r)$ also has even valuation $d$, impossible. Thus $d=h$ and $v_p(1+rs)>h$ by parity, forcing $v_p((r-s)/(1+rs))<0$. For $U=2Q,V=Q$, the product formula~\eqref{eq:jacobi-cocycle} makes $(q-b)/(1+qb)$ square to $eq$ (a $p$-adic unit), so $\overline{b}\ne\overline{q}$, forcing $\overline{b}=-\rho$.
\item Pass to $z=\sqrt{c}\,x$ over a local extension with valuation unchanged on $\QQ_p$, and put $\lambda=L/c$. Duplication gives $b=4qy_Q^2/C(q)^2$, so $v(y_Q)=v(C(q))>0$, and $y_Q^2=1+\lambda q-q^2$ forces $\lambda$ integral with $\overline{\lambda}=2\rho$. Hence $y^2=1+\lambda a-a^2$ reduces to $0$ at $a=\rho$ and to $4$ at $a=-\rho$. Doubling $2Q$ now gives a pole in $z(4Q)$ (as $v(C(b))>0$).
\item For any two poles $U,V$ of $z$, setting $u=1/z_U,v=1/z_V,X=y_Uu^2,Y=y_Vv^2$ gives $X^2=u^4+\lambda u^2-1$ (units), so the difference coordinate $(uY-vX)/(1+u^2v^2)$ lies in the maximal ideal; hence a difference of two poles cannot be a pole.
\item On the three interior gap-$2$ pairs $(1,3),(2,4),(3,5)$, adding $\pm 2Q$ to an endpoint of residue $\rho$ preserves residue $\rho$ (denominator reduces to $2$, endpoint $y$ to $0$, $y_{2Q}^2$ to $4$). If both endpoints had residue $-\rho$, both doubles $2P_i,2P_{i+2}$ would be poles with difference $\pm 4Q$ also a pole, contradicting Step~5. Thus all five interior residues $A_1,\dots,A_5$ equal $\rho$.
\item Applying Step~3 to $(1,3)$ and $(3,5)$, the difference factors square to $b$ (a unit), forcing both sum coordinates $z(2P_2),z(2P_4)$ to be poles; their difference is again $\pm 4Q$, contradicting Step~5.
\end{enumerate}
Hence $v_p(\kappa)$ is even at every prime $p$; positivity fixes the real sign, proving $C(q),C(b),C(e)\in(\QQ^\times)^2$. Reserving $Q$ for the underlying generator of each minimizing shape: for the consecutive progression $(Q,2Q,\dots,7Q)$, the odd labels are anchored by $D_1=1$ and the even ones by the square $D_2=C(a(Q))$, so $D_2,\dots,D_{13}$ are all squares and $D_{2n}=C(a(nQ))D_n^4$ forces $C(a(nQ))\in(\QQ^\times)^2$ for $1\le n\le 6$; for the odd progression $(Q,3Q,\dots,13Q)$ (step $2Q$), $C(a(2Q))$ makes $D_4$ square, its connected graph on $\{2,4,\dots,24\}$ makes all $D_{2n}$ ($1\le n\le 12$) square, and $D_{2n}=C(a(nQ))D_n^4$ yields $C(a(nQ))\in(\QQ^\times)^2$ for $1\le n\le 12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jacobi}(c)]
For $n\ge 2$, a first hit $[n]Q=T$ on $E$ means order $2n$, with later hits at odd multiples; M\"obius inversion on odd divisors yields the primitive branch counts $h(n)$ ($4,8,16,24,32,48,64,72,96,120,128,168$ for $2\le n\le 13$, verified by exact polynomial quotients of $D_n$ at $c=8/9$, total primitive degree $390$). At $T$, $D_n$ has pole order $\lfloor n^2/2\rfloor$ on $\PP^1_\xi$, always even. For $I=\{2,\dots,6\},\{2,\dots,13\},\{2,4,\dots,24\}$, respectively, take square roots of $D_n/D_2^{[2\mid n]}$ for $n\in I\setminus\{2\}$ on the comparison cover, and of all $D_n$ for $n\in I$ on the full cover. The functions $D_n$ descend to the abscissa line $\PP^1_\xi$ by inversion, the primitive parity rows are triangular (the primitive $2$-column remains in $D_4/D_2$), and away from $T$ the primitive points pair freely under inversion; thus the branch counts on $(\PP^1_\xi,E,J)$ are $(B/2,B,2B)$, and Lemma~\ref{lem:basic-tools}(b) yields the exact genera in Table~\ref{tab:step-genera}. For a fixed infinite-order step $Q$, edges of one sum differ by a constant times a square, and the $11$ sum fibers $[2]P=T-sQ$ on $E$ are disjoint of size~$4$ (size~$8$ on $J$) with private simple zeros, giving rank~$11$, $88$ branch points on $J$, and start genus $1+2^9\cdot 88=45057$. Applying Faltings' theorem \cite{Faltings1983} to the finitely many normalized components of the step cover and then to each fixed-step start cover proves finiteness on every fixed $J$.

For any fixed curve $J$ and a nonconstant family of septuples arising from maps defined over $\QQ$ on a geometrically integral base of genus $\le 1$, Lemma~\ref{lem:basic-tools}(a) gives commensurable linear parts $m\phi,n\phi$; the two reduced zero fibers of~\eqref{eq:jacobi-div} have unequal sizes $(m+n)^2\deg\phi\ne(m-n)^2\deg\phi$ (including $m=\pm n$, since a constant combination contributes an empty fiber unless the edge is identically zero, which is forbidden), leaving odd support whenever two moving entries appear. Hence at most one moving entry can occur, and each of the $\ge 6$ remaining distinct nonzero constants would need a distinct branch value of the degree-$2$ coordinate $c/\xi$ on $E$ (which has at most~$4$), contradiction.

Along a fixed infinite-order step $Q$, for each fixed $h>0$, $D_{n+h}/D_{n-h}$ has the square class of $F(nQ,hQ)$, which branches simply at the two distinct points $T\pm hQ$ on $E$, giving genus $2$ over $E$ and $3$ over $J$; Faltings' theorem \cite{Faltings1983} gives finitely many indices in each fixed ratio class for this $h$, forcing upper density~$0$ for any finite set of classes (otherwise some fixed positive even gap would recur infinitely often within one class, since otherwise successive gaps on that parity tend to infinity). Put $a_n=a(nQ)$. Dividing the two identities for $D_{n-1}D_{n+1}$ and $D_{n-2}D_{n+2}$ by $D_n^2$ gives $1+qa_n$ and $D_2^2(1+ba_n)$, respectively; eliminating $a_n$ yields the Somos-$4$ recurrence $D_{n-2}D_{n+2}=\alpha D_{n-1}D_{n+1}+\beta D_n^2$ with $\alpha=D_2^2b/q$ and $\beta=D_2^2-\alpha$. Setting $u=D_{n-1}D_{n+1}/D_n^2$ and $v=D_nD_{n+2}/D_{n+1}^2$, direct substitution shows that $I(u,v)=uv+\alpha(u^{-1}+v^{-1})+\beta(uv)^{-1}$ is invariant under $(u,v)\mapsto(v,(\alpha v+\beta)/(uv^2))$; scaling $D_i$ by a geometric progression to make $D_n=D_{n+1}=1$, the two outer terms multiply to $(\alpha+\beta/u)(\alpha+\beta/v)=\alpha^2+\beta I-\beta uv$, and restoring scale yields the Somos-$5$ recurrence $D_{n-2}D_{n+3}=(\alpha^2+\beta I)D_nD_{n+1}-\beta D_{n-1}D_{n+2}$. At all-$1$ seeds both unit-coefficient exchanges give~$2$ (nonsquare), and any first two-term exchange with both coefficients nonzero and distinct monomials on an independent torus factors into a monomial times a reduced binomial (whose derivative is nonzero along a direction of differing exponent), excluding any formal automatic-squareness identity from independent seeds.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact branch counts and genera of Jacobi step covers (Lemma~\ref{lem:basic-tools}(b)).}
\label{tab:step-genera}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Step conditions & Rank $j$ & Branch $B$ on $E$ & $\PP^1_\xi$ genus & $E$ genus & $J$ genus \\
\midrule
Comparisons to $6$ & $4$ & $84$ & $153$ & $337$ & $673$ \\
All (with diagonals) to $6$ & $5$ & $84$ & $305$ & $673$ & $1345$ \\
Comparisons to $13$ & $11$ & $780$ & $197633$ & $399361$ & $798721$ \\
All to $13$ & $12$ & $780$ & $395265$ & $798721$ & $1597441$ \\
Even comparisons to $24$ & $11$ & $2452$ & $625665$ & $1255425$ & $2510849$ \\
All even to $24$ & $12$ & $2452$ & $1251329$ & $2510849$ & $5021697$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Auxiliary curves, \texorpdfstring{$\ge 6$}{>= 6} odd places, and Edwards obstructions}\label{subsec:aux-edwards}

\begin{proof}[Proof of Theorem~\ref{thm:aux-edwards}(a)--(c)]
\emph{(a)} By Theorem~\ref{thm:jacobi}(b), $S^2=1+q^2\in(\QQ^\times)^2$ ($q=cx(Q)^2$; take $S>0$).
\begin{itemize}
\item On $E_1:Y^2=X^3+c^2X$, $P_1=(c^2x(Q)^2,c^2x(Q)S)$ is rational with $X>0$. Over $\QQ(\sqrt{c})$, $E_1\cong M:Y^2=X^3+X$, whose reductions mod~$3$ and~$7$ have orders $4,8$ (and $16,64$ in residue degree~$2$), killing every odd torsion prime. An order-$4$ point has $X=|c|$ by duplication and real signs; if $X$ is a square then $Y^2=2|c|^3$ is impossible. Since $P_1$ has square $X$, and so does every double by the duplication formula, neither order~$4$ nor a higher $2$-power is possible. Thus $P_1$ is nontorsion, excluding $c=\pm r^2,\pm 2r^2$ (whose twists $Y^2=X^3+X,X^3+4X$ have algebraic rank~$0$).
\item On the classical model $L=c^2-1$ with $A=x(Q)$ ($0<|A|<1$, $d_0=1-A^2>0$, $z=cA$), $E_2:Y^2=X(X+d_0)(X+d_0A^2)$ carries the rational point $P_2=(d_0/z^2,\,d_0y_QS/z^3)$ on the identity component $X>0$ with nonzero ordinate (since $X(X+d_0)(X+d_0A^2)=d_0^3(1+z^2)(1+A^2z^2)/z^6$ with $d_0(1+z^2)=y_Q^2$ and $1+A^2z^2=1+q^2=S^2$). By Mazur's theorem \cite{Mazur1977}, full $2$-torsion leaves orders $3,4,6,8$. In order~$3$, $U=P_2$ is a double; in order~$6$, $3U=(0,0)$ on the identity component, so $X(2U)=d_0^2A^2/X(U)$ is a square. Either way $X(U)$ and $d_0$ are squares, and then $X=d_0|A|$ gives $Y^2=d_0^3A^2(1+|A|)^2$ and an order-$4$ point by duplication, contradicting Mazur (full $2$-torsion, order~$4$, and order~$3$ cannot coexist). For order~$4$ or~$8$, the relevant order-$4$ point on the identity component has the same $X,Y^2$, forcing $d_0$ square, and its $X$ is square (directly in order~$4$, or from duplication in order~$8$); thus $|A|=t^2$ and $1-t^4=d_0$, impossible since $Y^2=X^3-X$ has rank~$0$. Hence $P_2$ is nontorsion. At $A=\pm 3/5$, rescaling by $(625/16,(25/4)^3)$ yields $Y^2=X(X+9)(X+25)$, which has algebraic rank~$0$ and torsion abscissas $\{0,-9,-25,\pm 15\}$ (none of which matches the positive square $25/z^2$), excluding $A=\pm 3/5$ uniformly for all $c\in\QQ^\times$.
\item On $E_3:Y^2=X(X+1)(X-q^2)$, $P_3=(-A^2,A^2y_Q)$ is rational (both sides equal $A^4y_Q^2$). Here $q^2$ is the largest root, with positive square differences $q^2$ and $1+q^2$, so rational halves $(q^2\pm|q|S,Y)$ exist; full rational $2$-torsion and a rational point of order~$4$ exclude odd torsion by Mazur \cite{Mazur1977}. Any half of a rational nonidentity $2$-torsion point must halve the largest root by the real slot signs: in order~$8$, the double lies on the identity component with abscissa $q^2+|q|S$, so the shifted slot $|q|S$ is square, giving $|q|/S=t^2$ and $1-t^4=1/S^2$ (rank~$0$ on $Y^2=X^3-X$); in order~$4$, $A^2(y_Q^2-1-q^2)=q^2(1+q^2)-(A^2+q^2)^2=0$, so $1+qb=(1+5q^2)/(1+q^2)$ is square by the gap-$3$ comparison and places $(1/q^2,S\sqrt{1+5q^2}/q^3)$ on the rank-$0$ curve $Y^2=X(X+1)(X+5)$ (torsion abscissas $\{0,-1,-5\}$, incompatible with $1/q^2>0$). Thus $P_3$ is nontorsion.
\end{itemize}

\emph{(b)} For a nonconstant rational-function family $(c(t),A(t),q(t))$ over $\QQ(t)$, repeating the local proof of Theorem~\ref{thm:jacobi}(b) at geometric places (residue characteristic~$0$) and fixing the constant class at a good rational specialization shows $P_1,P_2,P_3$ are generically nontorsion. A constant $c$ is excluded by the fixed-curve result of Theorem~\ref{thm:jacobi}(c); if $A$ were constant, $d_0/z^2$ would move on the fixed $E_2$, and if $q$ were constant, $-A^2$ would move on the fixed $E_3$, both impossible from a line. For $c$ take $\pi Q$ on $Y^2=X(X-1)(X+c^2)$, for $q$ take $P_3$ on $E_3$, and for $A$ take $P_2$ on $E_2$ (with four critical values $0,\infty,\pm\iu$ for $c,q$ and $0,\infty,\pm 1$ for $A$). Following \cite{SchuttShioda2010}, these base elliptic surfaces over $\PP^1$ have fibers $(I_4,I_4,I_2,I_2)$ (for $c,q$) and $(I_4,I_4,I_2^*,I_2^*)$ (for $A$), with trivial ranks $10,10,20$; pullback of degree $m$ with $s_0$ distinct preimages over the four critical values and $k_*$ retained stars gives $12\chi=12m+6k_*$, root lattice rank $12m+5k_*-s_0$, and $\rank\le 2g-2-2m+s_0=R_{\mathrm{out}}$, forcing $R_{\mathrm{out}}\ge 1$ for every moving parameter among $c,A,q$.

Now pass to the smooth double cover $C_s:s^2=c(t)$ of $\PP^1_t$. The two points $f=(q,sx(Q)S)$ and $g=(b,sx(2Q)\sqrt{1+b^2})$ define anti-invariant $\QQ$-morphisms $C_s\to M:Y^2=X^3+X$ (which cannot live on a split or genus-$0$ cover since $q$ is nonconstant). Suppose $g(C_s)=1$. Neither $f$ nor $g$ is constant (an anti-invariant constant would have order $\mid 2$ and nonzero finite rational abscissa, impossible on $M$), so by Lemma~\ref{lem:basic-tools}(a) their rational linear parts are $m\phi,n\phi$ ($mn\ne 0$). On $M$, translation by $T_0=(0,0)$ sends $X\mapsto 1/X$ and the automorphism $I(X,Y)=(-X,\iu Y)$ negates $X$, so the mixed zero divisor of $1+X_fX_g=1+qb$ is $(f+Ig=T_0)+(f-Ig=T_0)$. Because $m\pm nI$ are nonzero separable isogenies and $1+qb$ is a square, these two reduced fibers must coincide, forcing equal kernels and $m+nI=u(m-nI)$ for some target automorphism $u\in\{\pm 1,\pm I\}$, whence $m=\pm n$ and $g=\pm f+K$ for a rational constant $K$ with $2K=O$. Here $K=O$ gives $b=q$ ($2\pi Q=\pm\pi Q$, torsion) and $K=T_0$ gives $1+qb=2\notin(\QQ(t)^\times)^2$, contradiction. Thus $g(C_s)\ge 2$, forcing $c(t)$ to have at least $6$ geometric odd places on $\PP^1$ and $\deg c(t)\ge 3$.

\emph{(c)} On the Edwards curve $U^2+V^2=1+dU^2V^2$ ($d=\pm c^2\notin\{0,1\}$) \cite{Edwards2007}, setting $x=U$, $y=V(1-dU^2)$ identifies the curve with $y^2=(1-x^2)(1-dx^2)$, and setting $z=cUV$, $W=V^2-U^2$ gives the pointed degree-$2$ quotient $J':W^2=1+(2d-4)z^2/c^2+z^4$ (kernel $(0,\pm 1)$), with addition denominator $1-z_1^2z_2^2$ and two $2$-torsion infinities $R,S$ translating $z\mapsto -1/z,1/z$. Thus $\Div(1+z_1z_2)=(P_1-P_2=R)+(P_1+P_2=S)-(P_1\in\{R,S\})-(P_2\in\{R,S\})$. For $d=+c^2>0$, both infinities of $J'$ have rational preimages on the completed Edwards curve (taking one coordinate infinite and the other $\pm 1/c$), placing the reciprocal translation in the torsion image; hence torsion caps $6$ ($d<0$) and $4$ ($d>0$) persist even with arbitrary entry sign flips because translation by the image of $(1,0)$ negates $z$ and preserves each torsion coset.

For a same-sign AP $P_i=P+iQ$ on $J'$, each edge $(i,j)$ records difference $[j-i]Q=R$, sum $2P+(i+j)Q=S$, and pole pairs at $i,j$; note that when $i+j=2h$, the proportional sum fiber $2(P+hQ)=S$ is still disjoint from the pole fiber $P+hQ\in\{R,S\}$ (since $2R=2S=O\ne S$). Direct $\FF_2$-rank computation gives rank~$19$ (and $16$ for fixed infinite-order step~$Q$, with $58$ branch points on $J'$ and $116$ upstairs, yielding genera $950273$ on $J'$ and $1900545$ on the Edwards curve). For the upper bounds and principality: for $B\in\{R,S\}$, write $P_B,Q_B$ for the two axis classes pulled back from $[B]$ and $C_B$ for the mixed class $[P+Q=B]-P_B-Q_B$. Lemma~\ref{lem:picard-2tors} applies with either target by shifting a cubic root to zero and using $1-ab/(X_1X_2)$ on $Y^2=X(X+a)(X+b)$, and the divisor of $1+z(P)z(Q)$ gives $C_R=C_S$. Grouping identical fibers with their integer coefficients before halving, the mixed coefficient vanishes (by $2(i+j)-2i-2j=0$), and the two axis differences have coefficients given by the row count and the sum of $ij$; both are even by the augmented rank calculation (rank remains $19$), so normalizing the principal half at the product origin proves principality over $\QQ$. For fixed nontorsion $Q$, the four points of $[2]P=S-sQ$ sum to $-2sQ$, and the pole pair at $i$ sums to $R+S-2iQ$; for an even incidence relation, grouping fibers before halving produces a degree-$0$ divisor with point sum $-\#\mathrm{rows}\,(R+S)=O$ (since the sum columns force even row count), hence principal (with constants squares geometrically). Finally, on a fixed Edwards curve, no nonconstant family of septuples arises from $\QQ$-maps on a geometrically integral base of genus $\le 1$: a moving entry opposite a nonzero constant leaves simple poles; passing to the common isogeny parameter (odd orders persist under the \'etale pullback), two moving entries of unequal coprime absolute slopes $m>n>0$ have a large zero fiber of size $(m+n)^2\ge 9$ meeting the other zero fiber in at most $\gcd(m+n,m-n)^2\le 4$ points and the four individual pole fibers in at most one each; and for equal magnitudes (slopes $1,\pm 1$), excluding an identically zero edge, the four moving zeros must be covered by all four poles counted with multiplicity, giving $K=S$ for $P_2=P_1+K$ and $K=R$ for $P_2=K-P_1$, whence $z_1z_2=1$ and edge $2$, impossible since $2$ is nonsquare on a geometrically integral rationally defined base.
\end{proof}

\section{Separated abelian coordinates and genus-\texorpdfstring{$2$}{2} Kummer quartics}\label{sec:abelian-kummer}

\begin{proof}[Proof of Theorem~\ref{thm:abelian-kummer}(a)]
Let $A$ be a positive-dimensional abelian variety over a characteristic-zero field $k$, and let $a:A\dashrightarrow\PP^1$ be a nonconstant separated rational function (meaning that the odd mixed prime support of $1+a(P)a(Q)$ on $A\times A$ is contained in inverse images of divisors under $P+Q$ or $P-Q$, allowing arbitrary one-variable factors). Work geometrically on the open where $a$ is finite and nonzero; no boundary divisor over a zero or pole of $a$ can be a mixed zero (fixing the other variable generically), and a mixed zero exists because $-1/a(P)$ is attained generically. Every irreducible mixed component $M\subset A\times A$ dominates both factors (otherwise it would equal a divisor times $A$, contradicting nonconstancy of $a$). Since the critical locus $da=0$ is proper by separability, $a(P)\,da(Q)\ne 0$ at the generic point of \emph{each} mixed component $M$, proving that $M$ occurs with multiplicity~$1$ and cannot be absorbed by a square factor.

By the separation hypothesis and irreducibility/reducedness of pullbacks under $(P,Q)\mapsto P\pm Q$, each mixed component $M$ is the full pullback of an irreducible divisor $Z\subset A$ under $P+Q$ or $P-Q$. In the sum case, $a(z-P)=-1/a(P)$ identically for general $z\in Z$, so $a$ is invariant under translation by $z-z'$ for all $z,z'\in Z$ (and similarly for $P-Q$). Considering the closure of the graph of $a$ shows that $B=\mathrm{Stab}_A(a)\subsetneq A$ is a closed subgroup scheme containing the closure of $Z-Z$, which has dimension $\ge\dim Z=\dim A-1$ (fixing one argument). Thus the identity component $B^\circ$ is an abelian subvariety of codimension~$1$, descending to $k$ if $a$ is $k$-rational; descending first along the connected generic cosets of $B^\circ$ and then quotienting by $B/B^\circ$, $a$ descends to a rational function on the elliptic curve $E=A/B$. (In particular, no simple abelian surface admits a separated coordinate.) Projecting each mixed component to $E\times E$ maps $Z$ to a single point (since $Z-Z\subset B$), covering the mixed zero set on $E\times E$ by whole sum/difference fibers; since the stabilizer on $E$ is trivial, there is at most one translate of each type, so the separable degree of $a$ on $E$ is $\le 2$ (and $\ge 2$ since $g(E)=1$), hence equal to~$2$. Both fiber types occur by degree, and applying the difference translation twice preserves $a$, so it is a nonzero $2$-torsion point of $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:abelian-kummer}(b)]
Let $H:y^2=f(x)$ be a smooth genus-$2$ curve with monic quintic $f(x)=\sum_{j=0}^5f_jx^j$ ($f_5=1$), and represent two generic finite effective degree-$2$ divisors $D,D'$ on $H$ in Mumford coordinates $(A(x),hx+k)$ and $(B(x),Hx+K)$ with $A=x^2-sx+p$, $B=x^2-tx+r$, and $\disc(A)\disc(B)\Res_x(A,B)\ne 0$ (four distinct finite abscissas; note that disjoint point support alone does not exclude hyperelliptic conjugates sharing an abscissa, where $\Res_x(A,B)=0$ and no polynomial interpolates incompatible ordinates). Define the polar polynomial $\mathrm{pol}(u,v)=\sum_{i=0}^5 f_i(uv)^{\lfloor i/2\rfloor}b_i$, where $b_i=2$ for even $i$ and $b_i=u+v$ for odd $i$, and set the standard fourth Kummer coordinate $w=h^2-C(s,p)$ where $C(s,p)=f_2+f_3s+f_4s^2+s^3-sp$ (from $f(u)+f(v)-\mathrm{pol}(u,v)=(u-v)^2C(u+v,uv)$) and $w'=H^2-C(t,r)$ \cite{CasselsFlynn1996}.

By Riemann--Roch, $L(5\infty)$ has basis $\{1,x,x^2,y\}$, so $[D+D'-4\infty]\in\Theta$ if and only if a polynomial of degree at most~$2$ of the form $hx+k+mA(x)$ interpolates the four distinct abscissas (supplying the fifth intersection $P_5$ with $D+D'+P_5\sim 5\infty$), and similarly for $[D-D']\in\Theta$ upon negating $(H,K)$. Reducing $A\equiv a-bx\pmod{B}$ ($a=p-r,b=s-t$), the remainder of $hx+k+mA(x)$ modulo $B$ has coefficients $(h-mb,k+ma)$, so compatibility for $D\pm D'$ holds iff $a(h\mp H)+b(k\mp K)=0$. Multiplying the two signs gives $(ah+bk)^2-(aH+bK)^2$, and reducing via $2hk+sh^2=F_1,k^2-ph^2=F_0$ (where $f\bmod A=F_1x+F_0$) and their primed counterparts yields the exact simultaneous polynomial identity (in all five coefficients $f_0,\dots,f_4$):
\[
  (ah+bk)^2 - (aH+bK)^2 = \Res_x(A,B)\,(w - w' + sr - tp) = \Res_x(A,B)\,\mathbf{v}^T J_0 \mathbf{v}',
\]
where $\mathbf{v}=(1,s,p,w)^T$ and $J_0$ is the skew-symmetric anti-diagonal pairing with anti-diagonal entries $(-1,1,-1,1)$ ($\det J_0=1$); thus $\mathbf{v}^T J_0 \mathbf{v}'=0$ cuts out the union of the two theta tests.

Explicitly, on $y^2=x^5-x$, to compute the $2$-torsion translation by $[(1,0)+(-1,0)-2\infty]$, interpolate with $(x^2-1)(lx+m)$, solve $L(l,m)^T=(h,k)^T$, divide the residual polynomial by $A$, and negate the interpolant. On $((p+1)^2-s^2)(w-s)\ne 0$, the interpolation matrix ($\det L=(p+1)^2-s^2$) and the resulting projectivity in the basis $(1,s,p,w)$ are
\[
  L = \begin{pmatrix} s^2-p-1 & s \\ -sp & -p-1 \end{pmatrix},
  \qquad
  M = \begin{pmatrix}
    0 & -1 & 0 & 1 \\
    2 & 0 & 2 & 0 \\
    0 & -1 & 0 & -1 \\
    -2 & 0 & 2 & 0
  \end{pmatrix},
\]
which in affine coordinates sends $(s,p,w)\mapsto (2(p+1),-s-w,2(p-1))/(w-s)$, satisfies $M^2=-4I_4$, yields symmetric $S=J_0M$ with $\det S=16$, and preserves the Kummer quartic equation
\[
  Q(s,p,w) = -(p^2-sw)^2 + 2p^2 - 4ps^2 + 4pw^2 - 2sw - 1 = 0.
\]
More generally, whenever $M\in\mathrm{GL}_4(\QQ)$ represents a $2$-torsion translation with $M^2=\lambda I_4$ ($\lambda\in\QQ^\times$) and $S=J_0M=S^T$, we have $M^TJ_0=-J_0M$, so $M$ is similar to $-M^T$ and opposite eigenvalues have equal multiplicity, forcing $\det M=\lambda^2>0$ and $\det S=\det(J_0)\det(M)=\lambda^2>0$.

Now suppose $S\in\mathrm{Sym}_4(\QQ)$ has $\det S>0$ and seven distinct nonzero rationals $a_1,\dots,a_7$ satisfy $r_ir_j(1+a_ia_j)=v_i^TSv_j$ ($i\ne j$, $r_i\in\QQ^\times$) for seven points $v_i\in\QQ^4\setminus\{0\}$ on the Kummer quartic $\mathcal{K}\subset\PP^3$. Consider the nondegenerate rational quadratic space $(\QQ^6,B)$ with $B=S\oplus(-I_2)$, which has $\det B=\det S>0$. No totally isotropic $3$-plane can exist in $(\QQ^6,B)$: in a basis starting with such a $3$-plane, the Gram matrix $\bigl(\begin{smallmatrix}0&C\\C^T&D\end{smallmatrix}\bigr)$ has determinant $-(\det C)^2<0$, contradicting $\det B>0$ up to $(\QQ^\times)^2$ (independent of real signature). The seven vectors $w_i=(v_i,u_i)\in\QQ^6$ with $u_i=(r_i,r_ia_i)$ are pairwise orthogonal under $B$. Let $K$ be the span of the isotropic vectors among $w_1,\dots,w_7$, of dimension $k\le 2$. Since all $w_i\in K^\perp$ and the non-isotropic ones remain mutually orthogonal in $K^\perp/K$ (dimension $6-2k$), at least $7-(6-2k)=1+2k$ of the $w_i$ lie in $K$. Because $u_i\ne 0$ excludes $k=0$ and any two $u_i$ are linearly independent (by distinctness of $a_i$ and $r_i\ne 0$), $k=1$ cannot accommodate $3$ vectors; hence $k=2$, and at least five of the $w_i$ lie in the $2$-plane $K$. The projection $K\to\QQ^4$ is injective (since $(0,u)$ isotropic forces $-u\cdot u=0$, hence $u=0$ over $\QQ$), so at least five distinct projective points $[v_i]\in\mathcal{K}\subset\PP^3$ lie on a projective line $\ell\subset\PP^3$. Because $\deg\mathcal{K}=4$, B\'ezout's theorem forces the entire line $\ell$ to lie on $\mathcal{K}$.

\emph{Uniform line exclusion on every smooth genus-$2$ Kummer quartic.} Let $A=\Jac(H)$ over $\CC$ with smooth theta divisor $\Theta\subset A$, and let $\mathcal{K}\subset\PP^3$ be the singular Kummer quartic embedded by $|2\Theta|$ (for the explicit quartic $Q=0$ above, direct Gr\"obner elimination independently confirms that the two affine line charts $(s,p,w)=(v,m+jv,n+j^2v)$ and $(m,n,v)$ both yield coefficient ideal $(1)$, and the plane at infinity cuts the doubled smooth conic $p^2=sw$). Suppose $\ell\subset\mathcal{K}$ were a projective line. Because the $2:1$ quotient $A\to\mathcal{K}$ branches only at the $16$ nodes, it is generically \'etale over $\ell$, so its preimage in $A$ has generic length~$2$. It cannot split into two rational curves (an abelian variety contains no $\PP^1$), so taking the unique dominating integral curve $C\subset A$ of the reduced inverse image gives $2\Theta\cdot C=2$, hence $\Theta\cdot C=1$. For a general translate $a+\Theta$ (avoiding the finite singular set of $C$ and sharing no component by ampleness of $\Theta$), $(a+\Theta)\cdot C=1$, so the difference morphism $\widetilde{C}\times\Theta\to A$ is dominant of degree~$1$, hence birational. Composing its inverse with projection yields a dominant rational map $A\dashrightarrow\Theta$, defined outside a finite set by properness. Since $g(\Theta)=2$, pulling back two linearly independent global regular $1$-forms from $\Theta$ produces two linearly independent regular $1$-forms on $A$ (extending across the missing finite set since $\Omega^1_A$ is locally free on a smooth surface) whose wedge product vanishes identically because they come from a curve $\Theta$. Yet every global $1$-form on $A$ is translation-invariant, so any two linearly independent $1$-forms on an abelian surface have nowhere-vanishing wedge product. This contradiction proves that $\mathcal{K}\subset\PP^3$ contains no projective line, completing the proof of Theorem~\ref{thm:abelian-kummer}(b).
\end{proof}

\section{Exact symbolic and algebraic-rank verification}\label{sec:verify}

The companion Python script \texttt{verify\_paper2.py} (with recorded output \texttt{verify\_paper2.log}) checks selected exact identities, factorizations, incidence ranks, genus computations, and integer inequalities cited in Sections~\ref{sec:prelim}--\ref{sec:abelian-kummer}. For the listed rational curves it checks both PARI \texttt{ellrank} bounds, torsion orders, and the supplied points. All infinite, geometric, valuation, convergence, and birational arguments are proved in the text. The script uses SymPy and \texttt{cypari2} (tested on Python~3.13 with SymPy~1.14 and \texttt{cypari2}~2.2), takes no manuscript or log as input, uses no numerical height or analytic rank as evidence, refuses to run with assertions disabled (\texttt{-O}), and exits with status~$0$, empty standard error, and terminal line \texttt{PASS} when invoked from the companion directory via
\begin{center}
  \texttt{python3 -B verify\_paper2.py}
\end{center}
Specifically, \texttt{verify\_paper2.py} checks:
\begin{enumerate}
\item Split-cubic descent formulas, discriminants, parity rank and the $512$ signed choices in the branch example, its six ranks and trace vectors, translate identities, the mod-$9$ implication, and the numerical minimum in the anchor estimate.
\item Reciprocal identities, binomial and truncated local calculations, the second symmetric sum in the cubic, mod-$8$ and Artin--Schreier identities, twist formulas, auxiliary rank and torsion calculations, specified sign implications, and the $(5,19/3)$ example with its splitting point.
\item Product and group-law identities, the two subset diagnostics, the scaled quadruple, branch calculations for the specified projections, switched surface invariants and height arithmetic, a torsion specialization, ten torsion tests, and local evaluations.
\item Local doubling identities and selected formal arcs, cancellation and $j$-invariant algebra, fiber counts, five low-index eliminations, the shortcut octics, arithmetic rank and slot computations, and the finite reduction, height, and valuation data for the four exclusions.
\item Jacobi and Edwards addition identities, incidence ranks and augmented parity tests, selected diagonal identities and residue implications, step and start genus arithmetic, primitive quotients at $c=8/9$, auxiliary ranks, recurrence identities, and seven non-regularity diagnostics.
\item Generic polar interpolation for a monic quintic, the explicit $x^5-x$ translation, the two affine line ideals and the conic at infinity for that example, and the block determinant identity.
\end{enumerate}

\begingroup\interlinepenalty=10000
\bibliographystyle{plainnat}
\bibliography{refs}
\endgroup
\end{document}